\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=27mm,top=28mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{enumitem}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Lifting Morphisms and Realizing Objects in Ext Localizations},
  pdfauthor={Fangkai Cai}, pdfsubject={Finite-dimensional algebras and ordinary localization}}
\setlist[enumerate,1]{label=\textup{(\alph*)},leftmargin=2.3em,
  itemsep=2pt,topsep=4pt,parsep=0pt}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\newtheorem{example}[lemma]{Example}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newtheorem*{question}{Question}

\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\C}{\mathcal C}
\newcommand{\Dcat}{\mathcal D}
\newcommand{\G}{\mathcal G}
\newcommand{\Loc}{\mathcal L}
\newcommand{\Iid}{\mathcal I}
\newcommand{\Vect}{\mathsf{vect}_k}
\newcommand{\lmodcat}[1]{#1\text{-}\mathsf{mod}}
\newcommand{\rmodcat}[1]{\mathsf{mod}\text{-}#1}
\newcommand{\op}{\mathrm{op}}
\newcommand{\EE}{\mathrm{(E)}}
\newcommand{\SSS}{\mathrm{(S)}}
\newcommand{\chivec}{\vec{\chi}}
\newcommand{\Cchi}{\C_{\chivec}}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Nat}{Nat}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\pd}{pd}
\DeclareMathOperator{\Kar}{Kar}
\DeclareMathOperator{\add}{add}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\Mor}{Mor}
\DeclareMathOperator{\id}{id}
\newcommand{\sHom}{\underline{\Hom}}
\newcommand{\iHom}{\overline{\Hom}}
\newcommand{\sEnd}{\underline{\End}}
\newcommand{\iEnd}{\overline{\End}}
\newcommand{\iso}{\xrightarrow{\;\sim\;}}
\newcommand{\arxivlink}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}

\title[Lifting morphisms and realizing objects in Ext localizations]
  {Lifting Morphisms and Realizing Objects\\ in Ext Localizations}
\author{Fangkai Cai}
\date{}

\begin{document}
\begin{abstract}
Let $E$ be a finite-dimensional module of finite positive projective dimension over a
finite-dimensional algebra $R$. We localize the category of finite-dimensional
left $R$-modules at the maps inducing isomorphisms on all $\Ext_R^i(E,-)$.
We show that every graded map lifts precisely when $E$ is exceptional
and its syzygies of orders $0,\ldots,\pd_R E-1$ have scalar stable
endomorphisms and no stable maps between distinct orders.
In this case the lifts are unique.
For exceptional $E$, we separate degree zero from the
positive degrees. Write $F$ for the direct sum of the positive Ext functors
and $\Gamma$ for its algebra of natural endomorphisms. If $F(Y)$ is
injective over $\Gamma$, a graded map with target $\Ext_R^*(E,Y)$ lifts
precisely when its positive-degree part is $\Gamma$-linear, and its lift
is unique. When $\Gamma$ is semisimple, we classify the maximal full
subcategories on which cohomology induces an equivalence after localization.
The parameters are one-dimensional representations realized by modules.
For acyclic quivers with radical square zero, path counts determine these
parameters.
\end{abstract}
\maketitle

\section{Introduction}
\subsection{Motivation}

Fix a module $E$ and write $H^iX=\Ext_R^i(E,X)$. We invert the
module maps that induce isomorphisms in every degree. Suppose $1\le m=\pd_R E<\infty$ and write $H(X)=(H^iX)_{i=0}^m$. Even when every finite-dimensional graded vector space concentrated in degrees $0,\ldots,m$ is isomorphic to $H(Z)$ for some module $Z$, a given degree-preserving linear map $H(X)\to H(Y)$ may fail to lift to a morphism $X\to Y$ in the localization.

Consider the quiver with two branches
\[
       o\longrightarrow u\longrightarrow s,\qquad
       o\longrightarrow v\longrightarrow t
\]
and impose the relation that every path of length two vanishes. A
representation $X$ assigns a vector space to each vertex and a linear map
to each arrow. These data form a complex
\[
       X_o\longrightarrow X_u\oplus X_v
           \longrightarrow X_s\oplus X_t .
\]
The first differential uses the two arrows out of $o$, and the second acts
separately on the two branches. As we verify in
Section~\ref{subsec:quiver}, this complex computes Ext from the simple
module $S_o$. Here $S_x$ has a copy of the ground field at $x$ and zero
elsewhere.

For $d_0,d_1,d_2\ge0$ we have
\[
 H(S_o^{d_0}\oplus S_u^{d_1}\oplus S_s^{d_2})
 \cong(k^{d_0},k^{d_1},k^{d_2}).
\]
The obstruction to lifting maps comes from the two branches in degree two.
\[
 H^2X=\coker(X_u\to X_s)\oplus\coker(X_v\to X_t).
\]
Let $\pi_X$ be the idempotent endomorphism of $H^2X$ given by projection onto the first summand followed by its inclusion into $H^2X$.
For every module map $f:X\to Y$,
\[
 \pi_Y H^2(f)=H^2(f)\pi_X.
\]
When $H^2(f)$ is invertible, multiplying on both sides by its inverse
gives the same relation for that inverse. The decomposition gives $H^2S_s\cong H^2S_t\cong k$, with $\pi_{S_s}=1_{H^2S_s}$ and $\pi_{S_t}=0$. Since the commutation relation is preserved under composition, every localized morphism $h:S_s\to S_t$ satisfies
$$
 H^2(h)=H^2(h)\pi_{S_s}=\pi_{S_t}H^2(h)=0.
$$
In particular, no isomorphism between these two lines lifts.

\subsection{Natural operations and lifting}
In \emph{Natural maps of extension functors and a theorem of R.~G. Swan},
Hilton and Rees \cite{HR} identify natural maps between first Ext
functors with stable module maps. Let $\Omega^rE$ denote the $r$th syzygy of $E$ in a minimal projective resolution for $1\le r\le m$, with $\Omega^0E=E$. In our example and in general, dimension shifting gives a bijection between natural operations $H^i\to H^j$ and stable module maps $\Omega^{j-1}E\to\Omega^{i-1}E$ for $1\le i,j\le m$.
Every lift commutes with all these operations.

Krause's \emph{Auslander--Reiten duality for Grothendieck abelian
categories} \cite{K2} gives a stable representation for first Ext with
coefficients injective over the endomorphism algebra of the first argument
modulo maps through projectives. In the quotient by maps that factor through injective $R$-modules,
every injective module becomes a zero object. The functor $H^0$ cannot
factor through this quotient. Indeed, for an injective envelope $E\hookrightarrow I$,
\[
 \Ext_R^i(E,I)=0\quad(i>0),\qquad \Hom_R(E,I)\ne0 .
\]
Suppose $1\le m=\pd_R E<\infty$ and $E$ is exceptional, meaning that
$\End_R(E)=k\,1_E$ and $\Ext_R^i(E,E)=0$ for all $i>0$.
We split off degree zero in the ordinary localization
(Section~\ref{sec:zero}). Let $F=\bigoplus_{i=1}^m H^i$ and let the algebra $\Gamma=\Nat(F,F)$
of natural operations act on $F(Y)$ by $a\cdot v=a_Y(v)$.
Combining the splitting with the comparison in positive degrees, we obtain
the converse in Theorem~\ref{thm:B}. If $F(Y)$ is an injective left
$\Gamma$-module, then for every $X$ each family of linear maps
$u_i:H^iX\to H^iY$ $(1\le i\le m)$ commuting with all natural operations
between positive degrees lifts uniquely for any choice of linear map
$u_0:H^0X\to H^0Y$. Theorem~\ref{thm:A} characterizes when
every graded map lifts.

Restricting the allowed modules also restricts the intermediate
objects of a lift. In Section~\ref{sec:classification} we construct lifts inside each full subcategory determined in Theorem~\ref{thm:C} by a choice of one realizable character in each degree $1,\ldots,m$. These are precisely the maximal full subcategories for which $H$ induces an equivalence from the localization of the subcategory to the category of finite-dimensional graded vector spaces concentrated in degrees $0,\ldots,m$.
The two branches above give exactly two maximal choices
(Section~\ref{sec:examples}). Section~\ref{sec:literature} compares
the hypotheses with earlier localization results.

\paragraph{Use of AI.}
The author used OpenAI's ChatGPT to search the literature, expand
proofs and revise the exposition.

\section{The lifting and realization problems}\label{sec:results}

\subsection{Modules, complexes, and localizations}\label{subsec:setup}

Let $k$ be a field, and let $R$ be a finite-dimensional unital $k$-algebra.
We do not assume that $k$ is algebraically closed. Write
$\A=\lmodcat R$ for the category of finite-dimensional left $R$-modules
and $\Vect$ for the category of finite-dimensional $k$-vector spaces.
Unless specified otherwise, all modules and vector spaces are
finite-dimensional. We write $gf=g\circ f$ and multiply endomorphisms by
composition. The duality $D=\Hom_k(-,k)$ exchanges left and right modules.
We take a small skeleton when needed to form a localization. We use the
long exact sequences of Ext and the description of $\Ext^1$ by extensions.

\begin{definition}[Cohomology with respect to $E$]\label{def:cohomology}
Fix $E\in\A$ with $1\le m=\pd_R E<\infty$. Recall that a module is
projective if maps from it lift along epimorphisms. Projective dimension
is the least length of a projective resolution. Choose a minimal projective resolution
$$
 0\longrightarrow P_m\longrightarrow\cdots\longrightarrow P_0
 \xrightarrow{\partial_0}E\longrightarrow0,
$$
where $\partial_i:P_i\to P_{i-1}$ denotes the differential for $1\le i\le m$.
Thus each $P_i\to\im\partial_i$ is a projective cover, an epimorphism
from a projective module whose kernel is contained in its radical. The
radical of a module is the intersection of its maximal submodules. In
particular $\im\partial_i\subseteq\rad P_{i-1}$ for $i>0$.

The syzygies $\Omega^0E=E$ and $\Omega^iE=\im\partial_i$ for $1\le i\le m$
fit into short exact sequences
\begin{equation}\label{eq:syzygy}
 0\longrightarrow\Omega^{i+1}E\longrightarrow P_i
 \longrightarrow\Omega^i E\longrightarrow0
 \qquad(0\le i<m).
\end{equation}
For $X\in\A$, put $C^i(X)=\Hom_R(P_i,X)$ in degrees $0,\ldots,m$ and
zero elsewhere. The differentials of the cochain complex $C^\bullet(X)$ are given by $d_X^i(b)=b\partial_{i+1}$ for $0\le i<m$ and $d_X^i=0$ otherwise. Write
\[
 H^iX=\ker d_X^i/\im d_X^{i-1}=\Ext_R^i(E,X),\qquad
 H^0X=\Hom_R(E,X).
\]
A homomorphism $f:X\to Y$ acts by postcomposition and induces $H^i(f)$.
We use two functors
\[
 H=(H^0,\ldots,H^m):\A\longrightarrow
 \G=\prod_{i=0}^m\Vect,\qquad
 F=\bigoplus_{i=1}^m H^i:\A\longrightarrow\Vect .
\]
Morphisms in $\G$ preserve degree. For $V\in\Vect$ and $0\le i\le m$, we write $V[-i]$ for the object of $\G$ with $V$ in degree $i$ and zero elsewhere.
\end{definition}

\begin{definition}[The two localizations]\label{def:localizations}
Let $W$ consist of the maps $f$ for which all $H^i(f)$ are isomorphisms.
Let $W_+$ consist of those for which $F(f)$ is an isomorphism.
Since $F(f)$ is block diagonal, the latter condition tests precisely the
positive degrees. Write
\[
 Q:\A\longrightarrow\Loc=\A[W^{-1}],\qquad
 Q_+:\A\longrightarrow\Loc_+=\A[W_+^{-1}].
\]
We use ordinary category localizations. They have the same objects as
$\A$. Morphisms are finite composites of original arrows and formal
inverses, subject to the original composition laws and the two inverse
relations. A functor inverting the specified arrows factors uniquely
through this construction. Since $W\subseteq W_+$, there is a comparison
$U:\Loc\to\Loc_+$ with $UQ=Q_+$. We write $\bar H$ for the functor
induced on $\Loc$ and keep the notation $H^i$ for its components.
\end{definition}

A simple module is nonzero and has no nonzero proper submodule. A module
$I$ is injective if every map from a submodule to $I$ extends to the
ambient module. A finite-dimensional algebra is semisimple if every
finite-dimensional left module is a direct sum of simples, or equivalently
if every short exact sequence of such modules splits. In particular, all
these modules are injective. We impose no splitting-field hypothesis.

\subsection{Lifting maps between prescribed objects}\label{subsec:AB}

\begin{definition}[A lift]\label{def:lift}
For $X,Y\in\A$, a lift of $(u_i:H^iX\to H^iY)_{i=0}^m$ is a morphism
$h:X\to Y$ in $\Loc$ with $H^i(h)=u_i$ for all $i$. We seek preimages under
\begin{equation}\label{eq:phi}
 \Phi_{X,Y}:\Hom_{\Loc}(X,Y)\longrightarrow
 \bigoplus_{i=0}^m\Hom_k(H^iX,H^iY),\qquad
 h\longmapsto (H^i(h))_{i=0}^m .
\end{equation}
The functor $\bar H$ is full if all these maps are surjective, faithful if
all are injective, and fully faithful if all are bijective. A fully faithful
functor is an equivalence precisely when it is essentially surjective,
meaning that every target object is isomorphic to one in its image.
\end{definition}

\begin{definition}[Stable morphisms]\label{def:stable}
Write $\sHom_R(A,B)$ for $\Hom_R(A,B)$ modulo the maps that factor
through projective modules. Write $\iHom_R(A,B)$ for the quotient by
the maps that factor through injective modules. Each class of maps forms
a two-sided ideal, since finite direct sums combine factorizations.
The corresponding quotient categories $\underline{\A}$ and
$\overline{\A}$ retain the original objects. We write $\sEnd_R$ and
$\iEnd_R$ for their endomorphism algebras.
\end{definition}

\begin{theorem}[Lifting all graded maps]\label{thm:A}
The following conditions are equivalent.
\begin{enumerate}
\item For every $X,Y\in\A$, the map $\Phi_{X,Y}$ is surjective.
\item Both exceptionality $\EE$ and stable orthogonality $\SSS$ hold for $E$.
\[
\begin{aligned}
 \EE\quad &\End_R(E)=k\,1_E,\qquad \Ext_R^i(E,E)=0\quad(i>0),\\
 \SSS\quad &\sHom_R(\Omega^aE,\Omega^bE)=
 \begin{cases}
 k\, [1_{\Omega^a E}] &\text{if }a=b,\\
 0 &\text{if }a\ne b
 \end{cases}
 \qquad(0\le a,b<m).
\end{aligned}
\]
On the diagonal in $\SSS$, the scalar map from $k$ is required to be
an isomorphism.
\item For every $X,Y\in\A$, the map $\Phi_{X,Y}$ is bijective.
\end{enumerate}
Under these conditions $\bar H$ induces an equivalence
$\Kar(\Loc)\simeq\G$ after idempotent completion.
\end{theorem}

We call $E$ \emph{exceptional} when it satisfies $\EE$.
Definition~\ref{def:kar} recalls idempotent completion.
Under $\EE$, Theorem~\ref{thm:B} describes the image of $\Phi_{X,Y}$ for every $X\in\A$ and every $Y\in\A$ such that $F(Y)$ is an injective left module over the following algebra of natural operations.

\begin{definition}[The algebra of natural operations]\label{def:operations}
For vector-space-valued functors $G_1,G_2$, write $\Nat(G_1,G_2)$ for
the space of natural transformations with linear components. Set
\[
  \Gamma=\Nat(F,F),\qquad
  a\cdot v=a_X(v)\quad(a\in\Gamma,\ v\in F(X)).
\]
With composition as multiplication, $F(X)$ is a left $\Gamma$-module.
Let $\epsilon_i\in\Gamma$ be the projection onto $H^i$ followed by
its inclusion into $F$, for $1\le i\le m$. These are pairwise orthogonal
idempotents with sum $1$. Naturality makes $F(f)$ a $\Gamma$-module
homomorphism. For $f\in W_+$, the map $F(f)$ is bijective as a linear map. The inverse of a bijective $\Gamma$-module homomorphism is again $\Gamma$-linear. Since $W\subseteq W_+$, $F$ takes values in left $\Gamma$-modules on both localizations.

We use $\lmodcat\Gamma$ and $\rmodcat\Gamma$ for finite-dimensional
left and right modules, respectively, and $\Hom_\Gamma$ for morphisms
of left modules. Lemma~\ref{lem:orientation} proves that $\Gamma$ is
finite-dimensional.
\end{definition}

\begin{definition}[Idempotent completion]\label{def:kar}
An additive category has abelian groups of morphisms, bilinear composition
and finite biproducts, including a zero object. A biproduct of a finite family $(X_i)_{i=1}^n$ consists of an object $B$ with inclusions $\iota_i:X_i\to B$ and projections $\pi_i:B\to X_i$ for $1\le i\le n$ satisfying
$$
 \pi_i\iota_j=\begin{cases}
 1_{X_i}&\text{if }i=j,\\
 0&\text{if }i\ne j
 \end{cases}
 \qquad(1\le i,j\le n)
$$
and
$$
 \sum_{i=1}^n\iota_i\pi_i=1_B.
$$ In a $k$-linear category the morphism spaces are
$k$-vector spaces and composition is $k$-bilinear.

An idempotent $q:X\to X$ satisfies $q^2=q$. It splits if there are maps
$X\xrightarrow{r}Y\xrightarrow{j}X$ with $jr=q$ and $rj=1_Y$.
The idempotent completion $\Kar(\B)$ of an additive category $\B$ has
objects $(X,q)$ with $q$ idempotent. A morphism $(X,q)\to(Y,p)$ is
a map $h:X\to Y$ satisfying $h=phq$. The identity of $(X,q)$ is $q$.
The embedding $X\mapsto(X,1_X)$ is fully faithful. Let $T$ be a functor from $\B$ to a module category. Its extension $\widetilde T$ to $\Kar(\B)$ is given on objects by
$$
 \widetilde T(X,q)=\im T(q).
$$
For a morphism $h:(X,q)\to(Y,p)$, we have $T(h)=T(p)T(h)T(q)$, so the restriction of $T(h)$ defines
$$
 \widetilde T(h):\im T(q)\longrightarrow\im T(p).
$$
The extension of $\bar H$ to $\Kar(\Loc)$ takes images in $\G$ degree by degree.
\end{definition}

For a family as in Definition~\ref{def:lift}, put
$u_+=\bigoplus_{i>0}u_i$. Every $\Gamma$-linear map commutes with the
$\epsilon_i$ and hence preserves degree. The map $u_+$ is $\Gamma$-linear if and only if
\begin{equation}\label{eq:naturality}
 u_j\eta_X=\eta_Yu_i
 \qquad(1\le i,j\le m,\ \eta\in\Nat(H^i,H^j)).
\end{equation}
Indeed, projecting to $H^i$, applying $\eta$, and including $H^j$
in $F$ gives one matrix block of $\Gamma$. Every $a\in\Gamma$ is the
sum of the blocks $\epsilon_j a\epsilon_i$. Suppose that $\EE$ holds and $F(Y)$ is an injective left $\Gamma$-module. By Theorem~\ref{thm:B}, condition~\eqref{eq:naturality} ensures existence and uniqueness of the lift for any choice of $u_0:H^0X\to H^0Y$.

\section{Separating degree zero}\label{sec:zero}

Throughout this section assume $\EE$. To separate the degree-zero term in \eqref{eq:B}, we compute the kernel ideal of the comparison functor $U_\B$ from $L$ to $L_+$ defined below.

\subsection{Additivity and the relative setting}\label{subsec:relative}

Let $\B\subseteq\A$ be a full additive subcategory containing $E$ and
every injective of $\A$, closed under finite direct sums and isomorphisms.
We may assume that $\B$ is closed under isomorphisms. The inclusion of a full subcategory into its closure under isomorphisms is an equivalence. Since pre- and postcomposition with isomorphisms preserve membership in both $W$ and $W_+$, this inclusion induces an equivalence for each of the two localizations. Write
\[
 q:\B\to L=\Loc(\B)=\B[W_\B^{-1}],\qquad
 q_+:\B\to L_+=\Loc_+(\B)=\B[(W_+\cap\Mor\B)^{-1}],
\]
where $W_\B=W\cap\Mor\B$. We have $U_\B:L\to L_+$ with $U_\B q=q_+$.
For $\B=\A$ these are the functors of Definition~\ref{def:localizations}.
In general we use only arrows of $\B$ in our zigzags.

\begin{lemma}[Additivity of ordinary localization]\label{lem:additive}
The categories $L$ and $L_+$ are $k$-linear and additive. The localization functors $q$ and $q_+$, the comparison functor $U_\B$, the induced functor $H^0$ on $L$, and the induced functors $F$ on both categories are additive and $k$-linear. For every morphism $f$ in $\B$ that factors through an injective module in $\A$, we have $q_+(f)=0$.
\end{lemma}

\begin{proof}
Let $S$ be either inverted class. Since $H$ and $F$ preserve finite direct sums, $-\oplus B$ and $B\oplus-$ preserve $S$ for each $B\in\B$. The universal property of localization gives a functor in each variable separately, as in the proof of \cite[Lemma~2.2.1]{K1}. We suppress the localization functor on original arrows. For $f:X\to X'$ and $g:Y\to Y'$,
\[
\begin{aligned}
 (1_{X'}\oplus g)(f\oplus1_Y)&=(f\oplus1_{Y'})(1_X\oplus g),\\
 (1_X\oplus g)(f\oplus1_Y)^{-1}&=(f\oplus1_{Y'})^{-1}(1_{X'}\oplus g)
 \qquad(f\in S).
\end{aligned}
\]
The same calculation for $g^{-1}$ shows that $\oplus$ is bifunctorial on zigzags.
For $s:X\to Y$ in $S$,
\[
 s0_{A,X}=0_{A,Y}\ \Rightarrow\ s^{-1}0_{A,Y}=0_{A,X},\qquad
 0_{Y,A}s=0_{X,A}\ \Rightarrow\ 0_{X,A}s^{-1}=0_{Y,A}.
\]
Every zigzag from or to $0$ thus equals the corresponding zero map. The inclusions, projections, diagonal $\Delta$ and codiagonal $\nabla$ remain natural for formal inverses and hence for all zigzags. We recover $h:Z\to X\oplus Y$ from its components by
$$
 (\pi_Xh\oplus\pi_Yh)\Delta_Z=(\pi_X\oplus\pi_Y)\Delta_{X\oplus Y}h=h
$$
and $t:X\oplus Y\to Z$ from its restrictions by
$$
 \nabla_Z(t\iota_X\oplus t\iota_Y)=t\nabla_{X\oplus Y}(\iota_X\oplus\iota_Y)=t.
$$
Conversely, for $f:Z\to X$ and $g:Z\to Y$, the morphism $(f\oplus g)\Delta_Z$ has components $f$ and $g$ by naturality of the projections. For $u:X\to Z$ and $v:Y\to Z$, the morphism $\nabla_Z(u\oplus v)$ restricts to $u$ and $v$ by naturality of the inclusions.
Thus $X\oplus Y$ remains a biproduct. For $s:X\to Y$ in $S$, scalar naturality gives
\[
 (c1_Y)s=s(c1_X)\quad\Longrightarrow\quad
 s^{-1}(c1_Y)=(c1_X)s^{-1}.
\]
For $f,g:X\to Y$ and $c\in k$
define
\[
 f+g=\nabla_Y(f\oplus g)\Delta_X,\qquad cf=(c1_Y)f=f(c1_X).
\]
For $f,g,h:X\to Y$, the threefold diagonal and codiagonal give
$$
 (f+g)+h=\nabla_Y^{(3)}(f\oplus g\oplus h)\Delta_X^{(3)}=f+(g+h).
$$
Symmetry gives $f+g=g+f$, and the zero morphism satisfies $f+0=f$. Naturality of $\nabla$ and $\Delta$ gives distributivity of composition on the left and on the right, respectively.
Addition on original arrows agrees with their original sum.
The scalar identities on $1_Y$ now give
\[
 (c+d)f=(c1_Y+d1_Y)f=cf+df,\qquad c(df)=(cd)f,\qquad f+(-1)f=0.
\]
Each functor in the statement preserves $\oplus,\Delta,\nabla$ and
the scalar maps $c1_X$, hence is $k$-linear.

For maps through injectives,
\[
 X\xrightarrow{a}I\xrightarrow{b}Y,\ I\text{ injective}
 \ \Longrightarrow\ (0\to I)\in W_+
 \ \Longrightarrow\ q_+(I)\simeq0,\quad q_+(ba)=0.
\]
\end{proof}

\subsection{A natural retraction of evaluation}\label{subsec:evaluation}

\begin{definition}[Evaluation]\label{def:evaluation}
Let $J:\Vect\to\B$ send $V$ to $E\otimes_k V\cong E^{\dim_k V}$ with $R$
acting on $E$, and $u$ to $1_E\otimes u$.
The natural isomorphism
\[
 \Hom_R(J(V),X)\cong\Hom_k(V,H^0X),\qquad
 g\longmapsto \big(v\mapsto(e\mapsto g(e\otimes v))\big)
\]
identifies $1_{H^0X}$ with the evaluation map
\[
 e_X:JH^0X\longrightarrow X,\qquad e\otimes h\longmapsto h(e).
\]
Since $\End_R(E)=k1_E$, the map $v\mapsto(e\mapsto e\otimes v)$
identifies $V$ with $H^0J(V)$. We use this identification throughout.
By $\EE$ we have $H^0(e_X)=1$ and $FJ(V)=0$. For an injective $I$,
$F(I)=0=FJH^0(I)$, so $e_I\in W_\B$ and $q(e_I)$ is invertible in $L$.
\end{definition}

\begin{lemma}\label{lem:retraction}
In $L$ there is a natural transformation $p:\id_L\to JH^0$ satisfying
\begin{equation}\label{eq:retraction}
 p_Xe_X=1_{JH^0X},\qquad H^0(p_X)=1_{H^0X}.
\end{equation}
We suppress $q$ on original arrows and write $J$ for $qJ$.
\end{lemma}

\begin{proof}
To construct $p_X$, embed $X$ functorially in an injective.
For a vector space $V$, put $I(V)=\Hom_k(R,V)$ with
$(r\varphi)(t)=\varphi(tr)$ and $I(f)(\varphi)=f\varphi$.
Consider $X\in\A$, and denote $I(X)$ as the evaluation of $I$ on the underlying vector space of $X$. The $R$-linear map
$$
 a_X:X\longrightarrow I(X),\qquad a_X(x)(t)=tx,
$$
satisfies $\mathop{\mathrm{ev}}\nolimits_{1_R}a_X=1_X$ as a map of vector spaces. For $M\in\A$, evaluation at $1_R$ gives the natural isomorphism
$$
 \Hom_R(M,I(X))\xrightarrow{\sim}\Hom_k(M,X),\qquad
 g\longmapsto \mathop{\mathrm{ev}}\nolimits_{1_R}g.
$$
Hence $I(X)$ is injective. In $\A$ let $q_X:I(X)\twoheadrightarrow Q_X=\coker a_X$. The sequence
$$
 0\longrightarrow X\xrightarrow{a_X}I_X^0=I(X)
   \xrightarrow{b_X=a_{Q_X}\,q_X}I_X^1=I(Q_X)
$$
is exact at $X$ because $a_X$ has a $k$-linear left inverse. At $I_X^0$, exactness follows from
$$
 \ker b_X=\ker q_X=\im a_X,
$$
where the first equality holds because $a_{Q_X}$ is injective.
Consider $f:X\to Y$ as a morphism within $\B$. The identity $I(f)a_X=a_Yf$ gives
$$
 q_YI(f)a_X=q_Ya_Yf=0.
$$
Thus $q_YI(f)$ induces a unique map in $\A$ given by
$$
 \bar f:Q_X\longrightarrow Q_Y,\qquad
 \bar f(q_X(z))=q_YI(f)(z)\quad(z\in I(X)).
$$
Naturality of $a$ in $\A$ gives
$$
 I(\bar f)b_X=a_{Q_Y}\bar f q_X=a_{Q_Y}q_YI(f)=b_YI(f).
$$
The modules $I(X),I(Y),I(Q_X),I(Q_Y)$ belong to $\B$ because $\B$ contains every injective of $\A$. We form $q_X$, $a_{Q_X}$ and $\bar f$ in $\A$. Since $\B$ is full, $a_X,b_X,I(f)$ and $I(\bar f)$ are morphisms in $\B$ even if $Q_X$ or $Q_Y$ does not belong to $\B$.

We first split the kernel in degree zero. By left exactness of $H^0$, the sequence
$$
 0\to H^0X\xrightarrow{A=H^0a_X} H^0I_X^0\xrightarrow{B=H^0b_X}H^0I_X^1
$$
is exact. Choose $H^0I_X^0=\im A\oplus U$ and a complement to $\im B$.
Since $B|_U:U\iso\im B$, define
\[
\begin{aligned}
 r:H^0I_X^0&\to H^0X,& Ax+u&\mapsto x,& rA&=1,\\
 s:H^0I_X^1&\to H^0I_X^0,& Bu+w&\mapsto u,& Ar+sB&=1
\end{aligned}
\]
for $u\in U$ and $w$ in the second complement.

In $L$ we seek a factorization of $v_X=e_{I_X^0}^{-1}a_X$ through $J(A)$.
Naturality of evaluation gives
\[
 J(B)v_X=e_{I_X^1}^{-1}b_Xa_X=0,\qquad v_Xe_X=J(A).
\]
Let $p_X=J(r)v_X:X\to JH^0X$. Since $J$ is additive and $Ar+sB=1$,
$$
 J(A)p_X=(1-J(s)J(B))v_X=v_X.
$$
For the first identity in \eqref{eq:retraction}, we have
$$
 p_Xe_X=J(r)J(A)=J(rA)=1_{JH^0X}.
$$
Using $H^0(e_X)=1_{H^0X}$ gives
$$
 H^0(p_X)=H^0(p_Xe_X)=1_{H^0X}.
$$
Since $J(r)J(A)=1$, every solution of $J(A)p=v_X$ satisfies
$p=J(r)J(A)p=J(r)v_X$, independently of the complements.

To check naturality for $f:X\to Y$ in $\B$, use the copresentation again.
\[
\begin{aligned}
 J(H^0a_Y)p_Yf&=v_Yf=e_{I_Y^0}^{-1}I(f)a_X=J(H^0I(f))v_X\\
 &=J(H^0I(f))J(H^0a_X)p_X=J(H^0a_Y)J(H^0f)p_X .
\end{aligned}
\]
Cancelling the split monomorphism $J(H^0a_Y)$ gives
$$
 p_Yf=J(H^0f)p_X.
$$
If $f\in W_\B$, composing on the left with $J(H^0f)^{-1}$ and on the right with $f^{-1}$ gives
$$
 p_Xf^{-1}=J(H^0f)^{-1}p_Y.
$$
The resulting equations establish naturality across every zigzag in $L$.
\end{proof}

\subsection{The quotient ideal and the splitting}\label{subsec:ideal}

\begin{lemma}\label{lem:quotient}
Let $\Iid(X,Y)$ consist of the morphisms from $X$ to $Y$ in $L$ that factor through $J(V)$ for some $V\in\Vect$,
$$
 \Iid(X,Y)=\bigl\{ba:X\xrightarrow{a}J(V)\xrightarrow{b}Y,\ V\in\Vect\bigr\}.
$$
Then $U_\B$ is full, $\ker U_\B=\Iid$, and $U_\B$ induces an isomorphism of categories
\begin{equation}\label{eq:quotient}
 \overline U_\B:L/\Iid\xrightarrow{\sim} L_+,
 \qquad [f]\longmapsto U_\B(f).
\end{equation}
Here $L/\Iid$ has the same objects as $L$, and its morphism spaces are defined by
$$
 \Hom_{L/\Iid}(X,Y)=\Hom_L(X,Y)/\Iid(X,Y).
$$
\end{lemma}

\begin{proof}
Since $J(V)\oplus J(V')\cong J(V\oplus V')$, $\Iid$ is an ideal.
Consider $\pi:L\to L/\Iid$ as the functor associated to the quotient. Since $FJ(V)=0$, the map $0\to J(V)$ belongs to $W_+\cap\Mor\B$, so $U_\B J(V)\simeq0$.
Each morphism in $\Iid$ passes through a certain $J(V)$, thereby implying $\Iid\subseteq\ker U_\B$.
The induced functor $\overline U_\B$ satisfies
$$
 U_\B=\overline U_\B\pi.
$$

For the inverse functor we need $\pi(f)$ to be invertible for each
$f:X\to Y$ in $W_+\cap\Mor\B$.
If $H^0f$ is injective, choose $H^0Y=\im H^0f\oplus V$.
The inclusion $V\hookrightarrow H^0Y$ corresponds to $g:J(V)\to Y$, giving
\[
\begin{gathered}
 (f,g):X\oplus J(V)\to Y,\quad (x,e\otimes v)\mapsto f(x)+v(e),\\
 H^0(f,g)=(H^0f,\mathrm{inc}_V):H^0X\oplus V\iso H^0Y,\\
 F(f,g)=(F(f),0):F(X)\oplus0\iso F(Y).
\end{gathered}
\]
Thus $(f,g)\in W_\B$. Since $\pi J(V)\simeq0$, both factors of
$\pi(f)=\pi(f,g)\pi(\mathrm{inc}_X)$ are invertible.

For arbitrary $f:X\to Y$ in $W_+\cap\Mor\B$, let $a_X:X\hookrightarrow I_X^0$ be the embedding into an injective module constructed in the proof of Lemma~\ref{lem:retraction}.
The morphism $f$ factors as
$$
 X\xrightarrow{(f,a_X)} Y\oplus I_X^0\xrightarrow{\mathrm{pr}_1}Y.
$$
Since $a_X$ is injective,
$$
 \ker H^0(f,a_X)\subseteq\ker H^0a_X=0.
$$
We have $F(I_X^0)=0$ and $F(f)$ is an isomorphism, so
$$
 F(f,a_X):F(X)\iso F(Y)\oplus0.
$$
The first case applies to $(f,a_X)$. The projection also becomes invertible
because $\pi(e_{I_X^0}):\pi JH^0 I_X^0\iso\pi I_X^0$ has zero source.
Hence $\pi(f)=\pi(\mathrm{pr}_1)\pi(f,a_X)$ is invertible.

The universal property gives $V':L_+\to L/\Iid$ with $V'q_+=\pi q$.
The two composites fix original arrows and their designated inverses.
These arrows generate $L_+$, so $\overline U_\B V'=1_{L_+}$.
Since $\pi$ is surjective on morphisms, the images under $\pi$ of the generators of $L$ generate $L/\Iid$, giving $V'\overline U_\B=1_{L/\Iid}$.
The functor $\overline U_\B$ is faithful, so
$$
 \ker U_\B=\ker\pi=\Iid.
$$
Since $\pi$ is full, so is $U_\B=\overline U_\B\pi$.
\end{proof}

\begin{proposition}[The degree-zero splitting]\label{prop:Z}
For $X,Y\in\B$ there is a natural isomorphism
\begin{equation*}\tag{Z}\label{eq:Z}
 (H^0,U_\B):\Hom_L(X,Y)\iso
 \Hom_k(H^0X,H^0Y)\oplus\Hom_{L_+}(X,Y).
\end{equation*}
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:retraction}, $c_X=e_Xp_X$ is a natural idempotent.
Since $e_{J(V)}$ is invertible by evaluation, $c_{J(V)}=1$.
For $f=ba$, $a:X\to J(V)$, we have $ac_X=c_{J(V)}a=a$. Thus
\begin{equation}\label{eq:kernel}
 f\in\Iid(X,Y)\quad\Longrightarrow\quad
 f=fc_X=fe_Xp_X=e_YJ(H^0f)p_X .
\end{equation}
We have $\ker U_\B=\Iid$. The earlier equation demonstrates that $H^0$ is injective on $\Iid(X,Y)$. For $u\in\Hom_k(H^0X,H^0Y)$, the morphism $e_YJ(u)p_X$ lies in $\Iid(X,Y)$ because it factors via $JH^0X$. Since $H^0(e_Y)=1_{H^0Y}$ and $H^0(p_X)=1_{H^0X}$, we have
$$
 H^0(e_YJ(u)p_X)=H^0(e_Y)H^0(J(u))H^0(p_X)=u.
$$
The isomorphism
$$
 H^0:\Iid(X,Y)\iso\Hom_k(H^0X,H^0Y)
$$
has inverse $(H^0|_{\Iid})^{-1}(u)=e_YJ(u)p_X$.
To lift $(u,h)$, choose $g\in\Hom_L(X,Y)$ with $U_\B(g)=h$ by
Lemma~\ref{lem:quotient}. Correct only its degree-zero component.
\[
 (H^0,U_\B)(g+e_YJ(u-H^0g)p_X)=(H^0g,h)+(u-H^0g,0)=(u,h).
\]
Replacing $g$ by $g+d$ for $d\in\Iid(X,Y)$ adds
$d-e_YJ(H^0d)p_X=0$ by \eqref{eq:kernel}.
This proves \eqref{eq:Z}, since both components are natural.
\end{proof}

\section{Positive Ext and injective targets}\label{sec:positive}

\subsection{Representing the duals of positive Ext}\label{subsec:AR}

We use the finite-dimensional Auslander--Reiten formula
\cite[Proposition~6.3.5]{K1} to represent $DH^i$ on $\overline{\A}$.
The following construction specifies the representing maps.

\begin{definition}[The representing modules]\label{def:T}
For a finitely generated projective left module $P$, let
$P^\vee=\Hom_R(P,R)$ with $(\varphi r)(p)=\varphi(p)r$.
The evaluation isomorphism for $R$ extends to finite sums and summands,
\[
 P^\vee\otimes_R X\xrightarrow{\sim}\Hom_R(P,X),\quad
       \varphi\otimes x\longmapsto (p\mapsto\varphi(p)x)
 .
\]
The dual of the evaluation isomorphism and the tensor--Hom adjunction give isomorphisms natural in both $P$ and $X$
\begin{equation}\label{eq:dualproj}
 D\Hom_R(P,X)\cong D(P^\vee\otimes_R X)\cong\Hom_R(X,DP^\vee).
\end{equation}
Here $\lambda\in D(P^\vee\otimes_R X)$ maps to
$x\mapsto(\varphi\mapsto\lambda(\varphi\otimes x))$.
Exactness in $X$ makes $DP^\vee$ injective, with $(r\mu)(\varphi)=\mu(\varphi r)$.

Unlike the injectives in Section~\ref{sec:zero}, the modules
$I_i=D(P_i^\vee)$ for $0\le i\le m$ depend only on the fixed resolution of $E$.
For $1\le i\le m$ we have
\[
\begin{gathered}
 P_{i-1}^\vee\xrightarrow{\partial_i^\vee} P_i^\vee,\quad
 \varphi\mapsto\varphi\partial_i,\qquad
 \delta_i=D(\partial_i^\vee):I_i\to I_{i-1}.
\end{gathered}
\]
Set $I_{m+1}=0$ and $\delta_{m+1}=0$. The minimal presentation of
$\Omega^{i-1}E$ gives $\Tr(\Omega^{i-1}E)=\coker(\partial_i^\vee)$, so
\[
 T_i=\ker\delta_i=D\Tr(\Omega^{i-1}E),\qquad T=\bigoplus_{i=1}^m T_i.
\]
\end{definition}

\begin{lemma}\label{lem:representing}
For $1\le i\le m$ there are isomorphisms natural in $X$
\begin{equation}\label{eq:AR}
 D H^iX\cong
 \frac{\Hom_R(X,T_i)}
 {\im\big(\Hom_R(X,I_{i+1})\xrightarrow{\delta_{i+1}\circ-}\Hom_R(X,T_i)\big)}
 \cong\iHom_R(X,T_i).
\end{equation}
\end{lemma}

\begin{proof}
By exactness of $D$ and \eqref{eq:dualproj}, $D H^iX$ is the middle homology of
\[
 \Hom_R(X,I_{i+1})\xrightarrow{\delta_{i+1}\circ -}
 \Hom_R(X,I_i)\xrightarrow{\delta_i\circ -}\Hom_R(X,I_{i-1}).
\]
Since $\delta_i\delta_{i+1}=0$, the cycles and boundaries are
\[
 \ker(\delta_i\circ-)=\Hom_R(X,T_i),\qquad
 \im(\delta_{i+1}\circ-)=\delta_{i+1}\Hom_R(X,I_{i+1}).
\]
Each boundary factors through the injective $I_{i+1}$. To show that every map $X\to T_i$ factoring through an injective module belongs to the denominator of the first quotient in \eqref{eq:AR}, let $u:X\to I$ and $v:I\to T_i$ be arbitrary maps with $I$ injective. Evaluating the first quotient at $I$ gives
\[
\begin{aligned}
 0=D H^iI&=\Hom_R(I,T_i)/\delta_{i+1}\Hom_R(I,I_{i+1})\\
 &\Longrightarrow\ v=\delta_{i+1}w\quad(w:I\to I_{i+1})
 \ \Longrightarrow\ vu=\delta_{i+1}(wu).
\end{aligned}
\]
For $i=m$, $I_{m+1}=0$ forces $v=0$. All maps commute with precomposition in $X$.
\end{proof}

\subsection{Module structures and the direction of composition}
\label{subsec:orientation}

\begin{lemma}\label{lem:orientation}
Let $M_X=DF(X)\cong\iHom_R(X,T)$, with right $\Gamma$-action given by
$\lambda\cdot a=\lambda\circ a_X$. There is an algebra isomorphism
\begin{equation}\label{eq:theta}
 \theta:\Gamma^{\op}\iso\iEnd_R(T),\qquad
 u\cdot a=\theta(a)\circ u\quad(u\in\iHom_R(X,T)).
\end{equation}
In particular, $\Gamma$ is finite-dimensional and $M_T$ is isomorphic
to the regular right module $\Gamma_\Gamma$.
\end{lemma}

\begin{proof}
Since multiplication in $\Gamma$ is composition, the right action on $M_X$ satisfies
$$
 (\lambda\cdot a)\cdot b=\lambda a_X b_X=\lambda\cdot(ab)
 \qquad(\lambda\in M_X,\ a,b\in\Gamma).
$$
For each morphism $f$ in $\A$, the transformation $F(f)$ is $\Gamma$-linear due to naturality. Since $F(I)=0$ for every injective $I$, $DF$ vanishes on maps that factor through injectives and induces the functor
$$
 M:\overline{\A}^{\op}\to\rmodcat\Gamma,\qquad M([f])=D(F(f)).
$$
In $\Nat(M,M)$ only $k$-linearity is required of the components.
Pulling back along $\A\to\overline{\A}$ preserves and reflects naturality
since the quotient is full and fixes objects. Biduality, $D(ab)=(Db)(Da)$
and Yoneda applied to \eqref{eq:AR} give
\[
 \Gamma^{\op}\xrightarrow[\sim]{\,a\mapsto Da\,}\Nat(M,M)
 \xrightarrow[\sim]{\,t\mapsto t_T([1_T])\,}\iEnd_R(T).
\]
The inverse of the second map sends $v\in\iEnd_R(T)$ to postcomposition
by $v$. Indeed, for every natural endomorphism $t$,
\[
 t_X([u])=t_X(M(u)[1_T])=M(u)t_T([1_T])=t_T([1_T])[u].
\]
Let $\theta$ be the composite. Taking $t=Da$ gives
\[
 [u]\cdot a=(Da)_X([u])=(Da)_T([1_T])[u]=\theta(a)[u].
\]
We have $\dim_k\Gamma=\dim_k\iEnd_R(T)<\infty$ and
\[
 \Gamma_\Gamma\iso M_T,\quad b\mapsto\theta(b),\qquad
 \theta(b)\cdot a=\theta(a)\theta(b)=\theta(ba).
\]
Under \eqref{eq:AR}, $D\epsilon_i$ retains just the $T_i$-component, so
\[
 \theta(\epsilon_i)=[j_i p_i],\qquad
 T\xrightarrow{p_i}T_i\xrightarrow{j_i}T
 \quad\text{(projection and inclusion).}
\]
\end{proof}

\begin{lemma}[Comparison on direct summands]\label{lem:addT}
Let $\add T$ consist of modules isomorphic to direct summands of $T^n$ for $n\ge0$.
For $X\in\A$ and $Z\in\add T$ the natural isomorphisms
\begin{equation}\label{eq:addT}
 \iHom_R(X,Z)\xrightarrow{\sim}\Hom_{\rmodcat\Gamma}(M_Z,M_X)
     \xrightarrow{\sim}\Hom_\Gamma(F(X),F(Z))
\end{equation}
send $[s]$ to $M(s):[u]\mapsto[us]$ and then to $F(s)$.
\end{lemma}

\begin{proof}
Precomposition by $s:X\to Z$ is right $\Gamma$-linear since
\[
 M(s)([u]\cdot a)=\theta(a)[u][s]=\theta(a)[us]=M(s)([u])\cdot a.
\]
For $Z=T$, evaluation at the generator of $M_T\cong\Gamma_\Gamma$
inverts this comparison.
\[
 \Hom_{\rmodcat\Gamma}(M_T,M_X)\iso M_X,\quad
 \alpha\mapsto\alpha([1_T]),\qquad M(s)\mapsto[s]\quad(Z=T).
\]
Taking finite sums gives the comparison for $T^n$.
To restrict it to $Z\xrightarrow{j}T^n\xrightarrow{r}Z$ with $rj=1_Z$,
use $M(jrt)=M(t)M(jr)$ to match the two idempotents
\[
\begin{array}{rclcl}
 \iHom_R(X,T^n)&\to&\iHom_R(X,T^n),&&[t]\mapsto[jrt],\\
 \Hom_{\rmodcat\Gamma}(M_{T^n},M_X)&\to&\Hom_{\rmodcat\Gamma}(M_{T^n},M_X),&&
 \alpha\mapsto\alpha M(jr).
\end{array}
\]
$[u]\mapsto[ju]$ maps $\iHom_R(X,Z)$ bijectively to the range of the first idempotent, and its inverse is $[s]\mapsto[rs]$. The map $\beta\mapsto\beta M(j)$ sends $\Hom_{\rmodcat\Gamma}(M_Z,M_X)$ isomorphically onto the image of the second idempotent, with inverse $\alpha\mapsto\alpha M(r)$.
Here $M(j)M(r)=1$ and $M(ju)=M(u)M(j)$, so the induced map is
$[u]\mapsto M(u)$. Duality gives the natural isomorphism
$$
 \Hom_{\rmodcat\Gamma}(M_Z,M_X)\xrightarrow{\sim}
 \Hom_\Gamma(D^2F(X),D^2F(Z)),\qquad
 \alpha\longmapsto D\alpha.
$$
Let $\Gamma$-module $V$ be finite-dimensional, and define $\eta_V:V\iso D^2V$ as the natural isomorphism defined by $\eta_V(v)(\lambda)=\lambda(v)$. The second isomorphism in the lemma sends $\alpha$ to $\eta_{F(Z)}^{-1}D\alpha\,\eta_{F(X)}$. Since $M(u)=DF(u)$, naturality of $\eta$ gives
$$
 \eta_{F(Z)}^{-1}DM(u)\,\eta_{F(X)}
 =\eta_{F(Z)}^{-1}D^2F(u)\,\eta_{F(X)}
 =F(u).
$$
\end{proof}

\subsection{Finite-dimensional representatives for injective targets}
\label{subsec:representatives}

If $F(Y)$ is injective as in Theorem~\ref{thm:B}, we need a map
$Y\to Z$ with $Z\in\add T$ that induces an isomorphism on positive Ext.
We first show that for every finite-dimensional projective right $\Gamma$-module $P$ there exists $Z\in\add T$ such that $M_Z\cong P$.

\begin{lemma}\label{lem:projectives}
Every finite-dimensional projective right $\Gamma$-module $P$ is
isomorphic to $M_Z$ for some $Z\in\add T$.
\end{lemma}

\begin{proof}
Split a surjection $\Gamma^n\twoheadrightarrow P$ by projectivity.
Via $M_{T^n}\cong\Gamma^n$ this gives an idempotent $\pi$ on $M_{T^n}$
with $\im\pi\cong P$.
Lemma~\ref{lem:addT} gives a unique class $[t]\in\iEnd_R(T^n)$
with $M(t)=\pi$. Contravariance gives
\[
 M(t^2)=\pi^2=\pi \quad\Longrightarrow\quad [t]^2=[t]\in\iEnd_R(T^n)
 \qquad\text{(injectivity in \eqref{eq:addT}).}
\]
The representative $t$ need not be idempotent. To split its class, choose
$r>0$ with $\ker t^{2r}=\ker t^r$ by finite dimensionality. Suppose $z=t^r x\in\ker t^r$ holds for $x\in T^n$; then $t^{2r}x=t^r z=0$. Thus $x\in\ker t^{2r}=\ker t^r$, hence $z=t^r x=0$.
Rank--nullity gives
\begin{equation}\label{eq:fitting}
 T^n=Z\oplus Z',\qquad Z=\im t^r,\qquad Z'=\ker t^r.
\end{equation}
For either summand $W$, let $j_W,p_W$ be its inclusion and projection.
Both summands are $t$-invariant, so $t j_W=j_W(t|_W)$ and
\[
 [t|_W]^2=[p_W t^2 j_W]=[p_W t j_W]=[t|_W].
\]
The two classes are determined by $\ker(t|_Z)\subseteq Z\cap Z'=0$
and the nilpotence of $t|_{Z'}$.
The injective endomorphism $t|_Z$ of the finite-dimensional module $Z$ is invertible, so its idempotent class is $[1_Z]$. On $Z'$, we have $[t|_{Z'}]=[t|_{Z'}]^r=0$.
Let $j=j_Z$ and $p=p_Z$. Their respective restrictions yield $[t]=[jp]$. By contravariance,
$$
 \pi=M(t)=M(jp)=M(p)M(j).
$$
The relation $pj=1_Z$ gives
$$
 M(j)M(p)=M(pj)=1_{M_Z}.
$$
The restriction of $M(j)$ to $\im\pi$ is the inverse of the right $\Gamma$-module isomorphism
$$
 M(p):M_Z\iso\im\pi.
$$
Hence $M_Z\cong P$, and $Z\in\add T$ since $Z$ is a direct summand of $T^n$.
\end{proof}

\begin{corollary}\label{cor:target}
If $N$ is an injective left $\Gamma$-module, some $Z\in\add T$ satisfies
$F(Z)\cong N$. When $N=F(Y)$, there is a homomorphism of $R$-modules
\begin{equation}\label{eq:s}
 s:Y\longrightarrow Z,\qquad F(s):F(Y)\iso F(Z).
\end{equation}
\end{corollary}

\begin{proof}
Let $p:B\twoheadrightarrow C$ and $g:DN\to C$ be homomorphisms of right $\Gamma$-modules. Given any finite-dimensional module $V$, the natural evaluation isomorphism $\eta_V:V\to D^2V$ takes the form $\eta_V(v)(\lambda)=\lambda(v)$. Since $p$ is surjective, $Dp:DC\to DB$ is injective. The injectivity of $N$ gives a homomorphism $h:DB\to N$ such that
$$
 hDp=\eta_N^{-1}Dg.
$$
By naturality of $\eta$ and $D(\eta_N^{-1})=\eta_{DN}$,
$$
 p\eta_B^{-1}Dh=\eta_C^{-1}D(hDp)
 =\eta_C^{-1}D^2g\,\eta_{DN}=g.
$$
Thus $DN$ is projective. By Lemma~\ref{lem:projectives},
$DN\cong M_Z$ and $N\cong DM_Z\cong F(Z)$ for some $Z\in\add T$.
If $N=F(Y)$, choose an isomorphism $\alpha:M_Z\xrightarrow{\sim}M_Y$ of right $\Gamma$-modules. By \eqref{eq:addT}, there exists a class $[s]\in\iHom_R(Y,Z)$ such that $M(s)=\alpha$. Since $M(s)=DF(s)$, naturality of $\eta$ gives
$$
 F(s)=\eta_{F(Z)}^{-1}D\alpha\,\eta_{F(Y)},
$$
which is an isomorphism.
Every representative $s:Y\to Z$ satisfies \eqref{eq:s}.
\end{proof}

Thus $s$ belongs to $W_+$. We have imposed no condition on $H^0(s)$.
This is why we first compare the morphism spaces in $L_+$ and then use
Proposition~\ref{prop:Z}.

\subsection{Local objects and the relative comparison}\label{subsec:local}

Return to $\B,L,L_+$ of Section~\ref{subsec:relative}.
For $Z\in\B$ we test whether precomposition with each
$s:A\to B$ in $W_+\cap\Mor\B$ gives a bijection
$\iHom_R(B,Z)\to\iHom_R(A,Z)$, still using the injectives of $\A$.

\begin{lemma}\label{lem:local}
For $Z\in\B\cap\add T$ and $X\in\B$ the canonical map
\begin{equation}\label{eq:local}
 \lambda_X:\iHom_R(X,Z)\longrightarrow\Hom_{L_+}(X,Z),
 \qquad [g]\longmapsto q_+(g)
\end{equation}
is bijective.
\end{lemma}

\begin{proof}
Fullness of $\B$ supplies representatives in $\B$.
By Lemma~\ref{lem:additive}, $q_+$ kills their differences whenever
these factor through an injective, so $\lambda_X$ is well defined.
By \eqref{eq:addT}, the functor
\[
 B_Z=\iHom_R(-,Z)\cong\Hom_\Gamma(F(-),F(Z))
\]
inverts $W_+\cap\Mor\B$, inducing $\widehat B_Z:L_+^{\op}\to\Vect$.
The naturality square for $\lambda$ commutes on original maps.
For an inverted arrow both precomposition maps are bijections,
so the square also commutes for its inverse. Thus for $h:X\to Y$ in $L_+$,
\[
 \widehat B_Z(h):B_Z(Y)\to B_Z(X),\qquad
 \lambda_X(\widehat B_Z(h)v)=\lambda_Y(v)h .
\]
Taking $Y=Z$ and $v=[1_Z]$ gives the inverse
\[
 \rho_X:\Hom_{L_+}(X,Z)\to B_Z(X),\qquad
 h\longmapsto\widehat B_Z(h)([1_Z]).
\]
For $g:X\to Z$ in $\B$,
$$
 \rho_X\lambda_X([g])=[1_Zg]=[g].
$$
For $h:X\to Z$ in $L_+$, naturality gives
$$
 \lambda_X\rho_X(h)=\lambda_X(\widehat B_Z(h)([1_Z]))=\lambda_Z([1_Z])h=h.
$$
\end{proof}

\begin{proposition}[Relative form of Theorem~\ref{thm:B}]\label{prop:relative}
Assume $\EE$. Let $Y\in\B$ and suppose that $F(Y)$ is an injective left $\Gamma$-module and $F(Z)\cong F(Y)$ as left $\Gamma$-modules for some $Z\in\B\cap\add T$.
Then \eqref{eq:B} holds with $L$ in place of $\Loc$ for every $X\in\B$.
This isomorphism is natural contravariantly in $X$ and covariantly in $Y$, where $X$ ranges over $L$ and $Y$ ranges over the full subcategory of $L$ consisting of objects satisfying the hypotheses on $Y$.
\end{proposition}

\begin{proof}
Choose $Z\in\B\cap\add T$ and a $\Gamma$-isomorphism $\alpha:F(Y)\to F(Z)$.
By \eqref{eq:addT}, $\alpha$ corresponds to a class $[s]\in\iHom_R(Y,Z)$.
Any representative $s:Y\to Z$ belongs to $\B$ by fullness and satisfies
$F(s)=\alpha$. Thus $s\in W_+\cap\Mor\B$, so $q_+(s)$ is invertible in $L_+$.

Postcomposition with $q_+(s)$ and with $\alpha$ gives the two vertical
isomorphisms in the square
\[
\begin{array}{ccc}
 \Hom_{L_+}(X,Y)&\xrightarrow{\ F\ }&\Hom_\Gamma(F(X),F(Y))\\[-1pt]
 \Big\downarrow {\scriptstyle q_+(s)\circ-}&&
 \Big\downarrow {\scriptstyle \alpha\circ-}\\
 \Hom_{L_+}(X,Z)&\xrightarrow{\ F\ }&\Hom_\Gamma(F(X),F(Z)).
\end{array}
\]
The square commutes since $F(q_+(s)h)=\alpha F(h)$ for every
$h:X\to Y$ in $L_+$. The lower arrow occurs in the composite
\[
 \begin{gathered}
 \iHom_R(X,Z)\xrightarrow{\lambda_X}\Hom_{L_+}(X,Z)
 \xrightarrow{F}\Hom_\Gamma(F(X),F(Z)),\\
 [g]\longmapsto q_+(g)\longmapsto F(g).
 \end{gathered}
\]
The composite is an isomorphism by \eqref{eq:addT}, and $\lambda_X$
is an isomorphism by \eqref{eq:local}. Hence the lower arrow is an
isomorphism, and so is the upper one.

The upper arrow on the second summand of \eqref{eq:Z} gives the isomorphism
\[
 (1\oplus F)(H^0,U_\B)=(H^0,F)
\]
since $FU_\B=F$ on $L$. The choices of $Z$ and $s$ serve only to prove
bijectivity. Since $H^0$ and $F$ are functors on $L$, the isomorphism is natural contravariantly in $X$ on $L$ and covariantly in $Y$ on the full subcategory of $L$ defined by the hypotheses on $Y$.
\end{proof}

\subsection{Lifting to a fixed target}\label{subsec:proofB}

\begin{theorem}[Which maps lift]\label{thm:B}
Assume $\EE$. Let $Y\in\A$ and suppose $F(Y)$ is an injective left $\Gamma$-module. For every $X\in\A$ there is a canonical isomorphism
\begin{equation}\label{eq:B}
 (H^0,F):\Hom_{\Loc}(X,Y)\iso
 \Hom_k(H^0X,H^0Y)\oplus\Hom_\Gamma(F(X),F(Y)).
\end{equation}
This isomorphism is natural contravariantly in $X$ and covariantly in $Y$, where $Y$ ranges over the full subcategory of $\Loc$ consisting of objects $Y$ for which $F(Y)$ is injective.
If $\Gamma$ is semisimple, \eqref{eq:B} holds for all $X,Y$ and
$(H^0,F)$ induces an equivalence $\Kar(\Loc)\simeq\Vect\times\lmodcat\Gamma$.
If $E$ is also simple, this equivalence already holds on $\Loc$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
For $F(Y)$ injective, Corollary~\ref{cor:target} supplies the object $Z$
required by Proposition~\ref{prop:relative} with $\B=\A$. This proves
\eqref{eq:B}, naturally in $X$ and among such targets $Y$.

To recover the lift of $(u_i)$, suppose \eqref{eq:naturality} holds,
so $u_+=\bigoplus_{i=1}^m u_i$ is $\Gamma$-linear. The square in
Section~\ref{subsec:local} and Lemma~\ref{lem:quotient} give
\[
 \begin{gathered}
 \Hom_{\Loc}(X,Y)\xrightarrow[\text{onto}]{U}\Hom_{\Loc_+}(X,Y)
 \xrightarrow[\sim]{F}\Hom_\Gamma(F(X),F(Y)),
 \\ g\mapsto h_+\mapsto u_+.
 \end{gathered}
\]
Thus $h_+$ is unique and $g$ is any preimage under $U$.
Correcting degree zero gives the unique lift
\begin{equation}\label{eq:lift}
  h=g+e_YJ(u_0-H^0g)p_X,\qquad (H^0h,Fh)=(u_0,u_+).
\end{equation}
Indeed, the correction factors through $JH^0X$, so $Uh=h_+$,
and $H^0h=H^0g+(u_0-H^0g)=u_0$. By uniqueness, every choice of $g$ gives the same $h$.

Suppose now that $\Gamma$ is semisimple. Every $F(Y)$ is injective,
so $\Psi=(H^0,F)$ is fully faithful by \eqref{eq:B}.
Let $p$ and $q$ be idempotents on $X$ and $Y$, respectively, in $\Loc$. The extension $\widetilde\Psi$ to $\Kar(\Loc)$ is fully faithful by restriction to the images of $\Psi(p)$ and $\Psi(q)$ in $\Vect\times\lmodcat\Gamma$.
\[
\begin{aligned}
 q\Hom_{\Loc}(X,Y)p
 &\cong \Psi(q)\Hom_{\Vect\times\lmodcat\Gamma}(\Psi X,\Psi Y)\Psi(p)\\
 &\cong \Hom_{\Vect\times\lmodcat\Gamma}(\im\Psi(p),\im\Psi(q)).
\end{aligned}
\]
The second isomorphism sends $g$ to $g|_{\im\Psi(p)}$. Its inverse sends $f$ to $\iota_q f\pi_p$, where $\pi_p$ is $\Psi(p)$ with codomain restricted to $\im\Psi(p)$ and $\iota_q$ is the inclusion of $\im\Psi(q)$ into $\Psi Y$.

For $(V,N)\in\Vect\times\lmodcat\Gamma$, semisimplicity makes $N$
injective. Corollary~\ref{cor:target} gives $Z\in\add T$ with $F(Z)\cong N$.
To remove degree zero, use the idempotent $q_Z=1_Z-e_Zp_Z$.
Since $H^0(e_Zp_Z)=1$ and $FJ=0$, we have $\Psi(q_Z)=(0,1_{F(Z)})$. By the definition of the extension,
$$
 \widetilde\Psi(Z,q_Z)=\im\Psi(q_Z)=(0,F(Z))\cong(0,N).
$$
Together with $\Psi(J(V))\cong(V,0)$, this gives
$$
 \widetilde\Psi\bigl((J(V),1)\oplus(Z,q_Z)\bigr)\cong(V,N).
$$
This proves essential surjectivity on the completion.

Suppose $E$ is simple. For each $1\le i\le m$, every nonzero $f:P_{i-1}\to E$ has maximal kernel. By minimality, for all $f:P_{i-1}\to E$ we have
\[
 \im\partial_i\subseteq\rad P_{i-1}\subseteq\ker f,\qquad
 d_E^{i-1}(f)=f\partial_i=0 .
\]
For $1\le i\le m$, exceptionality and \eqref{eq:dualproj} give
\[
 \begin{aligned}
 \Hom_R(P_i,E)&\cong H^iE=0,\\
 H^0T_i=\Hom_R(E,T_i)&\subseteq\Hom_R(E,I_i)\cong D\Hom_R(P_i,E)=0.
 \end{aligned}
\]
Since $Z$ is a summand of a finite sum of copies of $T$, we have
$H^0Z=0$. The object $J(V)\oplus Z$ of $\Loc$ satisfies $\Psi(J(V)\oplus Z)\cong(V,N)$ in $\Vect\times\lmodcat\Gamma$. Hence $\Psi$ is essentially surjective on $\Loc$.
\end{proof}

For nonsimple $E$, exactness of $C^\bullet(E)$ in positive degrees
need not imply vanishing of its terms there. The argument then gives
a formal idempotent image without ensuring that $H^0Z=0$.

\section{Fullness and object realization}\label{sec:proofs}
\subsection{Computing the natural operations}\label{subsec:operations}

To apply Theorem~\ref{thm:B} to arbitrary graded maps, we need to know
when $\Gamma$ is spanned by the degree projections. To show that $\EE$ holds if $\Phi_{X,Y}$ is surjective for all $X,Y\in\A$, we also compute operations involving degree zero. In this
subsection each $H^i$ is regarded as a functor to $\Vect$.

\begin{lemma}\label{lem:zeroops}
For $j\ge0$ and $i>0$,
\begin{equation}\label{eq:zeroops}
      \Nat(H^0,H^j)\cong H^j E,\qquad \Nat(H^i,H^0)=0.
\end{equation}
\end{lemma}

\begin{proof}
Since $H^0=\Hom_R(E,-)$, naturality gives $\eta_X(f)=H^j(f)\eta_E(1_E)$ and hence
$$
 \Nat(H^0,H^j)\rightleftarrows H^j E,\qquad
 \eta\mapsto\eta_E(1_E),\qquad
 v\mapsto(f\mapsto H^j(f)v)\quad(f:E\to X).
$$
For $\eta:H^i\to H^0$, $i>0$, choose a monomorphism $a:X\hookrightarrow I$ with $I$ injective. Then $H^iI=0$ and
\[
 H^0(a)\eta_X=\eta_I H^i(a)=0,\quad H^0(a)\text{ injective}
       \quad\Longrightarrow\quad \eta_X=0.
\]
\end{proof}

\begin{lemma}[Positive-degree operations]\label{lem:HR}
For $1\le i,j\le m$ there are isomorphisms
\begin{equation}\label{eq:HR}
 \epsilon_j\Gamma\epsilon_i
 \cong\Nat(H^i,H^j)
 \cong\sHom_R(\Omega^{j-1}E,\Omega^{i-1}E).
\end{equation}
Under these identifications, composition of operations corresponds to
composition of stable maps in reverse order.
\end{lemma}

\begin{proof}
The first isomorphism takes the corresponding matrix block.
Applying $\Hom_R(-,X)$ to \eqref{eq:syzygy} gives
\[
 \Ext_R^{n+1}(\Omega^aE,X)\cong
 \Ext_R^n(\Omega^{a+1}E,X)\qquad(n\ge1)
\]
by projectivity of the middle term. Iterating gives
$H^i\cong\Ext_R^1(\Omega^{i-1}E,-)$, with the identity for $i=1$.
The second isomorphism is the Hilton--Rees theorem
\cite{HR}, also stated in \cite[Theorem~6]{M}. We include its argument to fix the variance.

Write $A=\Omega^{i-1}E$, $B=\Omega^{j-1}E$ and $h_U=\Hom_R(U,-)$.
Choose an exact sequence
$0\to K\xrightarrow{\ell}P\xrightarrow{\pi}A\to0$ with $P$ projective.
It gives a pointwise exact sequence of functors
\[
 h_P\longrightarrow h_K\longrightarrow\Ext_R^1(A,-)\longrightarrow0.
\]
Taking natural transformations into $\Ext_R^1(B,-)$ and applying
Yoneda to the representable terms gives
\[
 \Nat(\Ext_R^1(A,-),\Ext_R^1(B,-))
 \cong\ker\big(\Ext_R^1(B,K)\xrightarrow{\ell_*}\Ext_R^1(B,P)\big).
\]
Apply $\Hom_R(B,-)$ to the same short exact sequence. The connecting
map identifies this kernel with $\Hom_R(B,A)/\pi\Hom_R(B,P)$.
If $B\to A$ factors through a projective $P'$, the map $P'\to A$
lifts along $\pi$. Thus the denominator consists exactly of the
maps factoring through projectives.

Write $\xi$ for the chosen extension of $A$ by $K$.
The connecting map sends $b:B\to A$ to $b^*\xi$.
Every extension of $A$ by $X$ is a pushout $f_*\xi$ for some $f:K\to X$.
$\eta\in\Nat(\Ext_R^1(A,-),\Ext_R^1(B,-))$ is identified with $[b]\in\sHom_R(B,A)$ via the natural isomorphism established in the proof. Because $1_K$ is mapped to $\xi$ via $h_K(K)\to\Ext_R^1(A,K)$, the Yoneda isomorphism above transfers $\eta$ to $\eta_K(\xi)=b^*\xi$. Naturality and the compatibility of pushouts and pullbacks give
$$
 \eta_X(f_*\xi)=f_*\eta_K(\xi)=f_*b^*\xi=b^*(f_*\xi).
$$
Thus $\eta=\Ext_R^1(b,-)$, and $(bc)^*=c^*b^*$ for $c:C\to B$.
\end{proof}

In particular, setting $C_E=\bigoplus_{a=0}^{m-1}\Omega^aE$ yields
$F\cong\Ext_R^1(C_E,-)$ and $\Gamma\cong\sEnd_R(C_E)^{\op}$.
This gives a second way to compute $\Gamma$. The first uses the isomorphism $\theta$ from $\Gamma^{\op}$ to $\iEnd_R(T)$.

\subsection{Fullness in all degrees}
\label{subsec:proofA}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Suppose every $\Phi_{X,Y}$ is surjective. Let $0\le i,j\le m$ and $\eta\in\Nat(H^i,H^j)$. For $w:X\to Y$ in $W$, naturality gives
$$
 \eta_Y H^i(w)=H^j(w)\eta_X.
$$
Since $H^i(w)$ and $H^j(w)$ are isomorphisms,
$$
 \eta_X H^i(w)^{-1}=H^j(w)^{-1}\eta_Y.
$$
Each morphism $h:X\to Y$ within $\Loc$ can be expressed as a finite composition of images of arrows from $\A$ and formal inverses of elements in $W$. Thus $u=\bar H(h)$ satisfies $\eta_Yu_i=u_j\eta_X$.

For $i\ne j$, lift the projection onto degree $i$ to $p:X\to X$.
Then
\[
 \eta_X=\eta_XH^i(p)=H^j(p)\eta_X=0.
\]
For $i=j$, extend each $t\in\End_k(H^iX)$ by zero in the other
degrees and lift it. Thus
\[
 \eta_Xt=t\eta_X\quad\text{for all }t,\qquad
 \eta_X=\lambda_X1_{H^iX}\quad(H^iX\ne0).
\]
To compare the scalars, fix a simple quotient $S$ of $P_i\ne0$.
For $0\le a<m$ and $f:P_a\to S$, minimality of the resolution and simplicity of $S$ give
$$
 \im\partial_{a+1}\subseteq\rad P_a\subseteq\ker f.
$$
All differentials of $C^\bullet(S)$ therefore vanish. The chosen quotient map $P_i\to S$ gives
$$
 H^iS=\Hom_R(P_i,S)\ne0.
$$
For $H^iX\ne0$, lift a nonzero $u_i:H^iS\to H^iX$ extended by zero.
Then
\[
 (\lambda_X-\lambda_S)u_i=\eta_Xu_i-u_i\eta_S=0,
 \qquad \lambda_X=\lambda_S .
\]
Thus $\Nat(H^i,H^i)=k\,1_{H^i}$. Equations~\eqref{eq:zeroops}
and~\eqref{eq:HR} give $\EE$ and $\SSS$, respectively.

Conversely, suppose $\EE$ and $\SSS$ hold. By \eqref{eq:HR},
$$
 \Gamma=\bigoplus_{i=1}^m k\epsilon_i\cong k^m,
$$
where $\sum_{i=1}^m\lambda_i\epsilon_i$ maps to $(\lambda_i)_{i=1}^m$. Because $\epsilon_i$ corresponds to the projection onto degree $i$, a linear map $F(X)\to F(Y)$ is $\Gamma$-linear if and only if it respects degrees. Hence
$$
 \Hom_\Gamma(F(X),F(Y))=\bigoplus_{i=1}^m\Hom_k(H^iX,H^iY).
$$
Every $F(Y)$ is injective, so \eqref{eq:B} identifies $\Phi_{X,Y}$
with an isomorphism. This implies surjectivity as well.
Taking the $\epsilon_i$-components in Theorem~\ref{thm:B} yields
\[
 \Kar(\Loc)\simeq\Vect\times\lmodcat\Gamma\simeq\G .
\]
\end{proof}

\subsection{Realization by modules}
\begin{proposition}\label{prop:realization}
Assume $\EE$ and $\SSS$. The functor $\bar H$ is an equivalence if and
only if each $k[-i]$ is realized by a module. The objects $k[0]$ and
$k[-m]$ are always realized. When $m=2$, the remaining condition is
equivalent to the existence of an $X\in\A$ with
\begin{equation}\label{eq:pd2}
                  H^0X=H^2X=0,\qquad H^1X\ne0 .
\end{equation}
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:A}, only essential surjectivity remains.
Since $H$ preserves finite direct sums, it suffices to realize the summands in
\[
 (V_0,\ldots,V_m)\cong\bigoplus_{i=0}^m k[-i]^{\dim_k V_i}.
\]

Let $p_i:T\to T_i$ and $j_i:T_i\to T$ be the projection and inclusion for $1\le i\le m$. Then $\theta(\epsilon_i)=[j_i p_i]$. By \eqref{eq:AR}, \eqref{eq:theta}, the formula for positive-degree operations in Lemma~5.2 and $\SSS$, for $1\le i,j\le m$ we have
$$
 DH^j(T_i)\cong\iHom_R(T_i,T_j)\cong\epsilon_i\Gamma\epsilon_j
 \cong\begin{cases}k&i=j,\\0&i\ne j.\end{cases}
$$
The middle isomorphism sends $u$ to $\theta^{-1}([j_j]u[p_i])$ since $\theta$ reverses products in $\Gamma$.
Lemma~3.3 gives $p_{T_i}e_{T_i}=1_{JH^0T_i}$ in $\Loc$. As in Section~\ref{subsec:proofB}, we use the idempotent complementary to $e_{T_i}p_{T_i}$.
For $q_{T_i}=1-e_{T_i}p_{T_i}$,
\[
 H^0(q_{T_i})=0,\qquad F(q_{T_i})=1,\qquad
 \im\bar H(q_{T_i})\cong k[-i].
\]
The idempotent $q_{T_i}$ splits in $\Loc$ if and only if a module realizes $k[-i]$. Suppose $H(X_i)\cong k[-i]$ for some $X_i\in\A$. Choose an isomorphism $\alpha:H(X_i)\to\im\bar H(q_{T_i})$. Let $\pi$ be $\bar H(q_{T_i})$ with codomain restricted to its image and $\jmath$ the inclusion of that image into $H(T_i)$. Define $\rho=\alpha^{-1}\pi$ and $\iota=\jmath\alpha$.
Fullness gives lifts
\[
 T_i\xrightarrow{r}X_i\xrightarrow{s}T_i,\qquad
 \bar H(r)=\rho,\quad \bar H(s)=\iota.
\]
Faithfulness then gives
\[
 \rho\iota=1,\quad\iota\rho=\bar H(q_{T_i})
 \quad\Longrightarrow\quad rs=1_{X_i},\quad sr=q_{T_i}.
\]
Conversely, suppose $q_{T_i}$ splits through $X_i$ in $\Loc$ via $r$ and $s$ satisfying $rs=1_{X_i}$ and $sr=q_{T_i}$. The object $X_i$ is a module since $\Loc$ has the same objects as $\A$. The map $\bar H(s)$ induces an isomorphism
$$
 H(X_i)\xrightarrow{\sim}\im\bar H(q_{T_i})\cong k[-i]
$$
whose inverse on $\im\bar H(q_{T_i})$ is the restriction of $\bar H(r)$.

At the endpoints, $\EE$ gives $H(E)\cong k[0]$.
Since $I_{m+1}=0$, the denominator in \eqref{eq:AR} vanishes for $i=m$.
For $X=E$, exceptionality gives
$$
 H^0T_m=\Hom_R(E,T_m)\cong DH^mE=0.
$$
Together with the positive-degree calculation for $i=m$, this gives $H(T_m)\cong k[-m]$.
This settles $m=1$.

For $m=2$, a realization of $k[-1]$ satisfies \eqref{eq:pd2}.
Conversely, take $X$ as in \eqref{eq:pd2}. To leave just one dimension
in $H^1X$, choose a hyperplane $V\subset H^1X$.
Applying $\Hom_R(-,X)$ to $P_\bullet\otimes_k V$ gives
\[
 \Ext_R^1(E\otimes_k V,X)\cong\Hom_k(V,H^1X).
\]
Let $\xi$ correspond to the inclusion of $V$, and represent it by
\[
 0\longrightarrow X\longrightarrow M\longrightarrow E\otimes_k V
 \longrightarrow0 .
\]
The isomorphism $V\to H^0(E\otimes_k V)$ sends each $v\in V$ to the map $f_v:E\to E\otimes_k V$ given by $f_v(e)=e\otimes v$. The connecting map $\partial$ sends $v$ to the class of the pullback of the extension along $f_v$. Hence
\[
 \partial(v)=f_v^*\xi=v\in H^1X .
\]
By $\EE$, $H^j(E\otimes_k V)=0$ for $j>0$. The long exact sequence reduces to
\[
 0\to H^0M\to V\xrightarrow{\partial}H^1X\to H^1M\to0,
 \qquad 0=H^2X\to H^2M\to0.
\]
Thus $H^0M=H^2M=0$ and $H^1M\cong H^1X/V\cong k$.
\end{proof}

\begin{corollary}[Complexes over $k$]\label{cor:derived}
Let $D^{[0,m]}(\Vect)$ be the full subcategory of $D^b(\Vect)$ with cohomology
concentrated in degrees $0,\ldots,m$. Cohomology induces $D^{[0,m]}(\Vect)\simeq\G$.
\end{corollary}

\begin{proof}
Let $X=(X^i,d^i)$ be a bounded complex in $\Vect$, and let $B^i=\im d^{i-1}$ and $Z^i=\ker d^i$ for $i\in\mathbb Z$. Choose complements over $k$ so that
\[
 Z^i=B^i\oplus H_X^i,\qquad X^i=Z^i\oplus L^i,\qquad
 d^i|_{L^i}:L^i\xrightarrow{\sim}B^{i+1}.
\]
Let $H_X=(H_X^i,0)$, $H_X^i\iso Z^i/B^i$ via $z\mapsto[z]$. The decomposition of complexes is
$$
 X=H_X\oplus\bigoplus_{i\in\mathbb Z}\bigl(L^i\xrightarrow{d^i|_{L^i}}B^{i+1}\bigr),
$$
where the two-term summand indexed by $i$ lies in degrees $i$ and $i+1$. let $i_X:H_X\to X$ and $p_X:X\to H_X$ be the inclusion and projection associated to the summand $H_X$. They satisfy $p_Xi_X=1_{H_X}$.
The two-term summands are acyclic, so $i_X,p_X$ are quasi-isomorphisms. let $H$ represent the standard cohomology of complexes and $q_X:H_X\to H(X)$ the degree-wise isomorphism defined by $z\mapsto[z]$, with $H(X)$ endowed with the trivial differential. For a chain map $f:X\to Y$, the rule $H(f)([z])=[f(z)]$ gives
$$
 q_Y^{-1}H(f)q_X=p_Yfi_X.
$$
We interpret $H(f)$ as $q_Y^{-1}H(f)q_X$ within the selected complements in the subsequent factorizations.
In $D^b(\Vect)$,
$$
 p_X=i_X^{-1},\qquad f=i_YH(f)p_X,\qquad
 f^{-1}=i_XH(f)^{-1}p_Y\quad\text{if $f$ is a quasi-isomorphism}.
$$
Each morphism in $D^b(\Vect)$ arises as a composition of chain maps together with formal inverses of quasi-isomorphisms. At each intermediate object $p_Yi_Y=1_{H_Y}$, the factorization holds due to $Y$ and the composition-preserving nature of cohomology.
Define $J_0:\G\to D^{[0,m]}(\Vect)$ by assigning to each graded vector space the complex having identical graded components and a zero differential, and to each graded map the associated chain map. For every morphism $f:X\to Y$ in $D^{[0,m]}(\Vect)$, the factorization gives
$$
 f i_Xq_X^{-1}=i_Yq_Y^{-1}J_0H(f).
$$
the constructions $i_Xq_X^{-1}$ yield a natural isomorphism $i:J_0H\iso\id$. Because the differential of $J_0(V)$ vanishes for each $V\in\G$, it follows that $HJ_0=1_{\G}$.
\end{proof}

\section{Classification of maximal full subcategories}\label{sec:classification}
\subsection{Realizable characters}\label{subsec:C}
\begin{definition}[Realizable characters]\label{def:characters}
A character is a unital $k$-algebra homomorphism $\chi:\Gamma\to k$.
Write $k_\chi$ for the one-dimensional left module with action
$a\cdot t=\chi(a)t$. For $1\le i\le m$ put
\begin{equation}\label{eq:Xi}
 \Xi_i=\{\,\chi:\Gamma\to k\mid \chi(\epsilon_i)=1,\
     \exists\,X_i\in\A,\ H^0X_i=0,\ F(X_i)\cong k_\chi\,\},
\end{equation}
where $\chi$ ranges over characters and the isomorphism is
$\Gamma$-linear. The witness $X_i$ must be an actual $R$-module.
The conditions imply $H(X_i)\cong k[-i]$.

For a full subcategory $\C\subseteq\A$, put
$W_\C=W\cap\Mor\C$. We consider the property that the specific functor
induced by $H|_\C$ is an equivalence
\begin{equation}\label{eq:C}
 \bar H_\C:\C[W_\C^{-1}]\xrightarrow{\ \sim\ }\G .
\end{equation}
\end{definition}

\begin{theorem}[Maximal full subcategories]\label{thm:C}
Assume $\EE$ and suppose that $\Gamma$ is semisimple. The following
conditions are equivalent.
\begin{enumerate}
\item Every $V\in\G$ is realized by a module, that is, $H(X)\cong V$
for some $X\in\A$.
\item $\Xi_i$ is nonempty for each $1\le i\le m$.
\item Some full subcategory of $\A$ satisfies \eqref{eq:C}.
\end{enumerate}
For a tuple $\chivec=(\chi_i)_{i=1}^m\in\prod_i\Xi_i$, let $\Cchi$
be the full subcategory of objects $X$ satisfying
\begin{equation}\label{eq:scalar}
  a_Xv=\chi_i(a)v
  \qquad(a\in\Gamma,\ v\in H^iX,\ 1\le i\le m).
\end{equation}
These subcategories are closed under finite direct sums, direct summands
and extensions. They are precisely the maximal full subcategories satisfying
\eqref{eq:C}, ordered by inclusion of objects in $\A$. Every full
subcategory satisfying \eqref{eq:C} is contained in a unique such maximal
subcategory.
\end{theorem}

If $E$ is simple under the hypotheses of Theorem~\ref{thm:C}, then
Theorem~\ref{thm:B} realizes $(0,k_\chi)$ by a module for each character $\chi$. In this case
$\chi\in\Xi_i$ amounts to the single condition $\chi(\epsilon_i)=1$.

\subsection{Necessity and uniqueness}\label{subsec:necessity}

Let $\Dcat\subseteq\A$ be a full subcategory. We first derive a
necessary condition for \eqref{eq:C} without assuming semisimplicity
of $\Gamma$ or any closure properties of $\Dcat$.

\begin{lemma}\label{lem:forced}
If $\bar H_{\Dcat}$ is an equivalence, there is a unique tuple
$\chivec\in\prod_i\Xi_i$ such that $\Dcat\subseteq\Cchi$.
\end{lemma}

\begin{proof}
For $1\le i\le m$, choose $X_i\in\Dcat$ with $H(X_i)\cong k[-i]$
by essential surjectivity. On the line $F(X_i)=H^iX_i=kb_i$ the action
defines a character independent of the basis,
\[
 \chi_i:\Gamma\longrightarrow\End_k(kb_i)\cong k,\qquad
 a_{X_i}b_i=\chi_i(a)b_i .
\]
Since $\chi_i(\epsilon_j)=\delta_{ij}$ and $H^0X_i=0$, the module $X_i$
witnesses $\chi_i\in\Xi_i$.

For $X\in\Dcat$ and $v\in H^iX$, fullness of $\bar H_{\Dcat}$ lifts
the graded map $b_i\mapsto v$ to
\[
 h:X_i\longrightarrow X\quad\text{in }\Dcat[W_{\Dcat}^{-1}],
 \qquad F(h)b_i=v .
\]
The functor $F$ sends $W_{\Dcat}$ to $\Gamma$-isomorphisms, so $F(h)$
is $\Gamma$-linear even when $h$ involves formal inverses. Thus
\begin{equation}\label{eq:forced}
 a_Xv=a_XF(h)b_i=F(h)a_{X_i}b_i
       =F(h)(\chi_i(a)b_i)=\chi_i(a)v.
\end{equation}
This equality in $F(X)$ also rules out components in other degrees.
Hence \eqref{eq:forced} gives $\Dcat\subseteq\Cchi$. For any other
tuple $\vec\psi$ with $\Dcat\subseteq\C_{\vec\psi}$, the same witnesses give
\[
 \psi_i(a)b_i=a_{X_i}b_i=\chi_i(a)b_i
 \qquad(a\in\Gamma).
\]
Since $b_i\ne0$, we have $\psi_i=\chi_i$ for every $i$.
\end{proof}

The tuple has an algebraic interpretation. Let $e_i$ be the $i$th standard idempotent of $k^m$ for $1\le i\le m$. Since the idempotents $\epsilon_i$ are pairwise orthogonal and sum to $1$, the rule $\iota(e_i)=\epsilon_i$ defines a unital $k$-algebra homomorphism $\iota:k^m\to\Gamma$. The characters $\chi_i$ define a unital $k$-algebra homomorphism
$$
 r:\Gamma\longrightarrow k^m,\qquad
 a\longmapsto(\chi_i(a))_{i=1}^m.
$$
Since $r(\epsilon_j)=e_j$ for $1\le j\le m$, we have $r\iota=1_{k^m}$, so $r$ is a retraction of $\iota$.
Conversely, such a retraction gives characters with
$\chi_i(\epsilon_j)=\delta_{ij}$. If $\bar H_{\Dcat}$ is an equivalence and $r$ arises from $\Dcat$, then for each $1\le i\le m$ there exists $X_i\in\Dcat$ such that $H^0X_i=0$ and $F(X_i)\cong k_{\chi_i}$ as left $\Gamma$-modules. Images in $\Kar(\Loc)$ alone do not suffice.

Only essential surjectivity on the lines $k[-i]$ for $i>0$ and
fullness on maps out of their witnesses entered the proof.

\subsection{Lifts inside the chosen subcategory}\label{subsec:sufficiency}

Assume $\EE$ and semisimplicity of $\Gamma$. Choose $\chi_i\in\Xi_i$
for every $1\le i\le m$. Even a full inclusion can cease to be full after
localizing the two categories separately, as Example~\ref{ex:internal}
will show. We therefore prove \eqref{eq:C} inside $\Cchi$.

\begin{lemma}[Closure properties]\label{lem:closure}
Put $S_{\chivec}=\bigoplus_{i=1}^m k_{\chi_i}$. Then
\begin{equation}\label{eq:membership}
 X\in\Cchi\quad\Longleftrightarrow\quad F(X)\in\add S_{\chivec}.
\end{equation}
The subcategory $\Cchi$ contains $E$ and every ambient injective.
It is closed under isomorphisms, finite direct sums, direct summands and
extensions.
\end{lemma}

\begin{proof}
Orthogonality gives $\chi_i(\epsilon_j)=\delta_{ij}$, so a copy of
$k_{\chi_i}$ in $F(X)$ lies in degree $i$. Choosing bases in the
homogeneous components gives
\[
 \eqref{eq:scalar}\quad\Longleftrightarrow\quad
 F(X)\cong_\Gamma\bigoplus_{i=1}^m k_{\chi_i}^{\oplus\dim_k H^iX}.
\]
Since the objects of $\add S_{\chivec}$ are precisely the finite sums
of these simple modules, this proves \eqref{eq:membership}.

We have $F(E)=0$ by $\EE$, and $F$ vanishes on injectives.
The assertions on isomorphisms, sums and summands follow from
\eqref{eq:membership} by additivity of $F$.

For an extension $0\to X'\xrightarrow{f}X\xrightarrow{g}X''\to0$
with $X',X''\in\Cchi$, the long exact sequence gives
\[
 F(X')\xrightarrow{u=F(f)}F(X)\xrightarrow{v=F(g)}F(X''),
 \qquad \ker v=\im u .
\]
Both maps are $\Gamma$-linear. The quotient $\im u\cong F(X')/\ker u$
and the submodule $\im v\subseteq F(X'')$ are sums of the chosen simples.
Semisimplicity of $\Gamma$ splits the resulting sequence
\[
 0\longrightarrow\im u\longrightarrow F(X)
 \longrightarrow\im v\longrightarrow0 ,
\]
so $F(X)\cong\im u\oplus\im v\in\add S_{\chivec}$ and $X\in\Cchi$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
If every graded object is realizable, a realization of $k[-i]$ gives
a character in $\Xi_i$ by the action on its positive part.
Conversely, choose witnesses $X_i$ for a tuple $\chivec$.
Each $X_i$ belongs to $\Cchi$ and $H(E)\cong k[0]$, so for $V\in\G$,
\[
 X_V=E^{\oplus\dim_k V_0}\oplus
 \bigoplus_{i=1}^m X_i^{\oplus\dim_k V_i}\in\Cchi,
 \qquad H(X_V)\cong V .
\]

To lift maps with target $Y\in\Cchi$, use semisimplicity to see that
$F(Y)$ is injective. Corollary~\ref{cor:target} in $\A$ gives
\[
 s:Y\longrightarrow Z,\qquad Z\in\add T,\qquad
 F(s):F(Y)\iso F(Z).
\]
By \eqref{eq:membership}, $Z\in\Cchi$ even if $T$ itself lies outside
$\Cchi$. Fullness gives $s\in W_+\cap\Mor\Cchi$, so $s$ becomes invertible
in the positive localization. We need no assumption on $H^0(s)$.

By Lemma~\ref{lem:closure}, $\Cchi$ is additive and contains $E$ and
all ambient injectives. Proposition~\ref{prop:relative}
therefore gives \eqref{eq:B} inside $\Cchi$. For every $X\in\Cchi$,
\[
 \begin{aligned}
 \Hom_{\Cchi[W_{\Cchi}^{-1}]}(X,Y)
 &\cong \Hom_k(H^0X,H^0Y)\oplus\Hom_\Gamma(F(X),F(Y))\\
 &\cong\bigoplus_{i=0}^m\Hom_k(H^iX,H^iY).
 \end{aligned}
\]
Indeed, a $\Gamma$-map preserves degrees by commuting with the
$\epsilon_i$. Conversely, for any $u_i:H^iX\to H^iY$ with $i>0$,
\[
 u_i(a_Xv)=u_i(\chi_i(a)v)=\chi_i(a)u_i(v)=a_Yu_i(v)
 \qquad(v\in H^iX).
\]
This proves full faithfulness. The objects $X_V$ give essential
surjectivity, hence \eqref{eq:C}. Any subcategory satisfying
\eqref{eq:C} realizes every graded object, completing the equivalence.

By Lemma~\ref{lem:forced}, each full subcategory $\Dcat$ satisfying
\eqref{eq:C} lies in a unique $\C_{\vec\psi}$. Suppose $\Cchi\subseteq\Dcat\subseteq\C_{\vec\psi}$. The uniqueness assertion of the same lemma holds for $\Cchi$ itself because $\bar H_{\Cchi}$ is an equivalence.
Thus $\chivec=\vec\psi$ and $\Dcat=\Cchi$. This proves maximality.
Every maximal $\Dcat$ equals the unique $\C_{\vec\psi}$ containing it.
\end{proof}

\begin{remark}[A fixed tuple of injective characters]\label{rem:tuple}
Assume $\EE$ and fix $\chivec\in\prod_i\Xi_i$. If each $k_{\chi_i}$
is injective, the same proof gives the closure properties, equivalence
and maximality for this $\Cchi$ without semisimplicity of $\Gamma$.
Indeed, $\im u$ in the proof of Lemma~\ref{lem:closure} is a finite sum
of the selected simples, hence injective. The short exact sequence
therefore splits. Each $F(Y)$ with $Y\in\Cchi$ is injective as well, so
Proposition~\ref{prop:relative} still applies. This argument leaves open
the case of a tuple containing a noninjective character module.
\end{remark}

\section{Quiver computations and examples}\label{sec:examples}

\subsection{Acyclic quivers with radical square zero}\label{subsec:quiver}

In this section $Q$ denotes a quiver. It has finitely many vertices and
arrows, possibly parallel arrows, and no oriented cycles. A sink is a
vertex without outgoing arrows. Fix a vertex $o$ from which every vertex
is reachable, and let $m\ge1$ be the length of a longest path.
A path is a sequence of composable arrows, its length being their number.
Write $e_v$ for the path of length zero at $v$. The path algebra $kQ$
has the paths as a basis. Its multiplication is concatenation in
composition order when defined, and zero otherwise. Let $J_Q$
be the ideal generated by the arrows, and take
\[
                             R=kQ/J_Q^2 .
\]
With our multiplication convention, left $R$-modules correspond to covariant representations of $Q$ satisfying the relations in $J_Q^2$. For a left $R$-module $X$, the space at each vertex $v$ is $X_v=e_vX$. Since $a=e_wae_v$ in $R$ for each arrow $a:v\to w$, the corresponding map $X_a:X_v\to X_w$ is given by $X_a(x)=ax$ for $x\in X_v$. A representation $X$ consists of vertex spaces $X_v$ and
maps $X_a:X_v\to X_w$ for arrows $a:v\to w$, with every two consecutive
maps composing to zero. A morphism is a family of linear maps commuting
with the arrow maps.

Let $S_v$ be the simple module supported at $v$ and let $P(v)=Re_v$.
The latter has a basis of paths of lengths zero and one starting at
$v$, and $\Hom_R(P(v),X)\cong X_v$. Take $E=S_o$ and let $V$ be the
set of nonsinks. For each vertex $v$ write $p_d(v)$ for the number of
paths of length $d$ from $o$ to $v$ and $p(v)=\sum_d p_d(v)$.
We count paths in the original quiver, including the empty path at $o$.

\begin{proposition}\label{prop:paths}
Set
\[
 \begin{aligned}
 K_v(X)&=\ker\left(X_v\xrightarrow{(X_a)}
                       \bigoplus_{a:v\to w}X_w\right),\\
 L_v(X)&=\coker\left(X_v\xrightarrow{(X_a)}
                       \bigoplus_{a:v\to w}K_w(X)\right).
 \end{aligned}
\]
The second map is defined since $X_bX_a=0$ for every $b$ out of $w$,
so $X_a(X_v)\subseteq K_w(X)$.
Then $\pd_R E=m$, the module $E$ satisfies $\EE$, and there are natural
isomorphisms
\begin{equation}\label{eq:paths}
 H^0X\cong K_o(X),\qquad
 H^{d+1}X\cong\bigoplus_{v\in V} L_v(X)^{\oplus p_d(v)}
              \quad(0\le d<m).
\end{equation}
\end{proposition}

\begin{proof}
The arrows out of $v$ form a basis of $\rad P(v)$ and are annihilated
by every arrow. We may take $S_v=P(v)/\rad P(v)$ for each vertex $v$. Sending each arrow $a:v\to w$ to the class of $e_w$ in the summand indexed by $a$ gives an isomorphism
$$
 \rad P(v)\cong\bigoplus_{a:v\to w} S_w.
$$
Taking the kernel of the projective cover $P(v)\to S_v$ thus extends each indexing path ending at $v$ by one arrow. We have $p_0(v)=\delta_{ov}$, and counting paths by their last arrow gives
$$
 p_{d+1}(w)=\sum_{a:v\to w}p_d(v)\qquad(d\ge0).
$$
Starting with $\Omega^0 E=S_o$, induction gives, for $0\le d\le m$,
\begin{equation}\label{eq:pathresolution}
 \Omega^dE\cong\bigoplus_v S_v^{\oplus p_d(v)},\qquad
 P_d\cong\bigoplus_v P(v)^{\oplus p_d(v)} .
\end{equation}
By reachability, a longest path starts at $o$. Every path of length
$m$ ends at a sink, so $\Omega^mE$ is projective. Each proper prefix
of a longest path ends at a nonsink $v$, giving a nonprojective summand
$S_v$ of $\Omega^dE$ at its length $d$. Hence $\pd_R E=m$.
Since $Q$ is acyclic, $p_d(o)=0$ for $d>0$. For $1\le d\le m$, the decomposition of $P_d$ and the fact that $E=S_o$ give
$$
 \Hom_R(P_d,E)\cong\bigoplus_v E_v^{\oplus p_d(v)}=0,
$$
so $\Ext_R^d(E,E)=0$ in this range. For $d>m$, we have $\Ext_R^d(E,E)=0$ by $\pd_R E=m$.
Together with $\End_R(E)=k$ this proves $\EE$.

Evaluation at $e_v+\rad P(v)$ gives a natural isomorphism $\Hom_R(S_v,X)\cong K_v(X)$. In particular, $H^0X=\Hom_R(S_o,X)\cong K_o(X)$. Applying $\Hom_R(-,X)$ to
$0\to\rad P(v)\to P(v)\to S_v\to0$ gives
\[
 0\to K_v(X)\to X_v\longrightarrow
 \bigoplus_{a:v\to w}K_w(X)\longrightarrow\Ext_R^1(S_v,X)\to0.
\]
Indeed, restriction sends $f:P(v)\to X$ to the family
$f(a)=X_af(e_v)$. Thus $\Ext_R^1(S_v,X)\cong L_v(X)$, which vanishes
at sinks. Dimension shifting and \eqref{eq:pathresolution} now give
\[
 H^{d+1}X\cong\Ext_R^1(\Omega^dE,X)
 \cong\bigoplus_{v\in V}L_v(X)^{\oplus p_d(v)}
\]
as asserted in \eqref{eq:paths}.
\end{proof}

\subsection{The entire localization and the number of maximal choices}
\label{subsec:count}

\begin{proposition}\label{prop:quiverloc}
Under the assumptions of Section~\ref{subsec:quiver}, with arbitrary
path multiplicities, we have
\begin{equation}\label{eq:quiverloc}
 \begin{gathered}
 \Gamma\cong\prod_{v\in V}\Mat_{p(v)}(k),\\[4pt]
 \Loc\xrightarrow[\ (K_o,(L_v)_{v\in V})\ ]{\ \sim\ }
          \Vect\times\prod_{v\in V}\Vect .
 \end{gathered}
\end{equation}
Here $\Mat_r(k)$ is the algebra of $r$ by $r$ matrices. A graded map
from $H(X)$ to $H(Y)$ lifts if and only if there are maps
$b_v:L_v(X)\to L_v(Y)$, one for each $v\in V$, such that in the
coordinates of \eqref{eq:paths} its degree $d+1$ component is
\[
                     \bigoplus_{v\in V}1_{k^{p_d(v)}}\otimes b_v
                     \qquad(0\le d<m).
\]
The degree-zero map is arbitrary. The lift, when it exists, is unique.
\end{proposition}

\begin{proof}
Grouping the summands of \eqref{eq:paths} by endpoint gives
\[
 F\cong\bigoplus_{v\in V} k^{p(v)}\otimes_k L_v,\qquad
 k^{p(v)}=\bigoplus_{d=0}^{m-1}k^{p_d(v)} .
\]
For $v\in V$, nonprojectivity gives $[1_{S_v}]\ne0$. For each $v\in V$, we have a natural isomorphism $L_v\cong\Ext_R^1(S_v,-)$. Distinct vertex simples have disjoint supports, and $\End_R(S_v)=k\,1_{S_v}$. For $v,w\in V$, the Hilton--Rees formula in the proof of Lemma~\ref{lem:HR} gives
$$
 \Nat(L_v,L_w)\cong\sHom_R(S_w,S_v)\cong
 \begin{cases} k & v=w,\\ 0 & v\ne w.\end{cases}
$$
Thus the matrix block at $v$ acts on all paths to $v$, including paths
of different lengths. The inverse of the algebra isomorphism in \eqref{eq:quiverloc} sends $(A_v)_{v\in V}$ to the natural operation whose component at $X$ in these coordinates is
$$
 \bigoplus_{v\in V} A_v\otimes 1_{L_v(X)}.
$$

For a left $\Mat_r(k)$-module $N$, let $E_{ab}$ be the matrix units.
The functor $N\mapsto E_{11}N$ has quasi-inverse $B\mapsto k^r\otimes_k B$.
For the standard basis $(e_j)$ of $k^r$ the comparison maps are
\[
 \begin{aligned}
 k^r\otimes_k E_{11}N&\longrightarrow N,
 &e_j\otimes u&\longmapsto E_{j1}u,\\
 N&\longrightarrow k^r\otimes_k E_{11}N,
 &n&\longmapsto\sum_{j=1}^r e_j\otimes E_{1j}n .
 \end{aligned}
\]
The maps are inverse since $E_{ab}E_{cd}=\delta_{bc}E_{ad}$ and $\sum_{j=1}^r E_{jj}=1$.
In block $v$, $E_{11}F(X)\cong L_v(X)$. Since $E$ is simple and
$\Gamma$ semisimple, applying this equivalence blockwise in
Theorem~\ref{thm:B} gives the localization in \eqref{eq:quiverloc}.

To read off the lifts, let $z_v$ be the identity of block $v$.
A $\Gamma$-map $u_+:F(X)\to F(Y)$ carries $z_vF(X)$ into $z_vF(Y)$
and restricts on $E_{11}F(X)$ to some $b_v:L_v(X)\to L_v(Y)$.
Every other copy is determined by this restriction,
\[
 u_+(e_j\otimes x)=u_+E_{j1}(e_1\otimes x)
 =E_{j1}(e_1\otimes b_vx)=e_j\otimes b_vx .
\]
Conversely, $1\otimes b_v$ commutes with every matrix unit in block $v$.
Restricting to paths of length $d$ gives the stated formula in degree
$d+1$. The equivalence gives uniqueness and leaves degree zero free.
\end{proof}

\begin{corollary}\label{cor:count}
Put $b_d=\sum_{v\in V}p_d(v)$. The functor $\bar H:\Loc\to\G$ is an
equivalence if and only if $b_d=1$ for every $0\le d<m$.
Let $U_i=\{v\in V:p(v)=p_{i-1}(v)=1\}$ for $1\le i\le m$. Then
\begin{equation}\label{eq:count}
 \#\{\,\text{maximal full subcategories satisfying \eqref{eq:C}}\,\}
                  =\prod_{i=1}^m |U_i|.
\end{equation}
For a choice $v_i\in U_i$ in each degree, the corresponding subcategory
consists exactly of the modules $X$ with $L_v(X)=0$ for every unselected
$v\in V$.
\end{corollary}

\begin{proof}
By \eqref{eq:pathresolution}, the projective sink summands disappear
in $\underline{\A}$. Thus Theorem~\ref{thm:A} gives, for $0\le d<m$,
\[
 \bar H\text{ an equivalence}
 \ \Longrightarrow\
 1=\dim_k\sEnd_R(\Omega^dE)=\sum_{v\in V}p_d(v)^2
 \ \Longrightarrow\ b_d=1 .
\]
Conversely, if every $b_d=1$, the proper prefixes of a longest path
are the only extendible paths at their respective depths. Their
endpoints $v_d$ are distinct by acyclicity. Hence $\Omega^dE\cong S_{v_d}$ in $\underline{\A}$ for $0\le d<m$. The stable morphism spaces between these distinct nonprojective simples give $\SSS$. Every nonsink is reachable from $o$, and every path from $o$ to a nonsink is extendible. Thus $V=\{v_0,\ldots,v_{m-1}\}$ and $p(v_d)=1$ for $0\le d<m$. The block decomposition in the preceding proposition gives $\Gamma\cong k^m$, with $\epsilon_{d+1}$ the identity of the factor at $v_d$. Since $E$ satisfies $\EE$, Theorem~\ref{thm:A} gives full faithfulness of $\bar H$. As $E$ is simple and $\Gamma$ is semisimple, Theorem~\ref{thm:B} gives an equivalence
$$
 (H^0,F):\Loc\xrightarrow{\sim}\Vect\times\lmodcat\Gamma.
$$
The equivalence from $\lmodcat\Gamma$ to $\prod_{i=1}^m\Vect$ sends $N$ to $(\epsilon_iN)_{i=1}^m$. Since $\epsilon_iF(X)=H^iX$ for $1\le i\le m$, the resulting functor to $\G$ is $\bar H$, which is therefore essentially surjective.

For the subcategory count, allow arbitrary path multiplicities and let $z_v$ be the identity of the block $\Mat_{p(v)}(k)$ for each $v\in V$. The $z_v$ are pairwise orthogonal idempotents with sum $1$, so a character sends exactly one $z_v$ to $1$ and all the others to $0$. Simplicity makes its restriction
$\Mat_{p(v)}(k)\to k$ injective, forcing $p(v)=1$. On this block the
character $\chi_v$ is the scalar coordinate and
\[
 \chi_v(\epsilon_i)=1\quad\Longleftrightarrow\quad p_{i-1}(v)=1 ,
\]
since $\epsilon_i$ projects onto paths of length $i-1$.
Theorem~\ref{thm:B} realizes $(0,k_{\chi_v})$ by a module. Hence
$\Xi_i\cong U_i$, and Theorem~\ref{thm:C} gives the count.
Choose $v_i\in U_i$ for $1\le i\le m$ and let $\chivec=(\chi_{v_i})_{i=1}^m$. Since each selected block is a copy of $k$, $F(X)\in\add S_{\chivec}$ if and only if $z_vF(X)=0$ for every unselected $v\in V$. The block at $v$ is
$$
 z_vF(X)\cong k^{p(v)}\otimes_k L_v(X)\qquad(v\in V).
$$
Since $p(v)\ge1$ for every $v\in V$, \eqref{eq:membership} gives
$$
 X\in\Cchi\quad\Longleftrightarrow\quad L_v(X)=0\text{ for every }v\in V\setminus\{v_1,\ldots,v_m\}.
$$
\end{proof}

\subsection{Using the path criteria}\label{subsec:path-examples}

\paragraph{Testing only the top degree.}
Under the hypotheses of Section~\ref{subsec:quiver}, a full subcategory
satisfying \eqref{eq:C} exists if and only if $U_m\ne\varnothing$.
This is also equivalent to realizability of $k[-m]$ by a module.

Indeed, a realization of $k[-m]$ gives a character in $\Xi_m$, so
$U_m\ne\varnothing$. Conversely, take $v\in U_m$ and the unique path
\[
                o=v_1\longrightarrow v_2\longrightarrow\cdots
                          \longrightarrow v_m=v.
\]
Since $v$ is a nonsink, the path of length $m-1$ from $o$ to $v$ extends along an arrow $v\to w$ to a path of length $m$. The vertex $w$ must be a sink, since an arrow $w\to u$ would give a path of length $m+1$, contradicting the maximality of $m$.
If there were another path to some $v_i$, even one of a different
length, appending the fixed suffix from $v_i$ to $v_m$ would produce
a second path to $v$. Thus $v_i\in U_i$ for all $i$, so the product in
\eqref{eq:count} is nonzero. Any equivalence in \eqref{eq:C} realizes
the top degree. The argument includes $m=1$, when the path consists
only of $o$.

\begin{example}[Two branches]\label{ex:branches}
Return to the branches $o\to u\to s$ and $o\to v\to t$ in the
introduction. The equivalence \eqref{eq:quiverloc} identifies $\Loc$
with $\Vect^4$, and in these coordinates
\[
          \bar H:(K_o,L_o,L_u,L_v)\longmapsto(K_o,L_o,L_u\oplus L_v).
\]
Here $(L_u,L_v)(S_s)=(k,0)$ and $(L_u,L_v)(S_t)=(0,k)$.
Every lift preserves the two summands, so a map from $S_s$ to $S_t$
in $\Loc$ induces zero in degree two. Since $U_1=\{o\}$ and $U_2=\{u,v\}$, the set $\Xi_1$ has one element and $\Xi_2$ has two. Of the two maximal full subcategories $\C$ for which $\bar H_\C$ is an equivalence, one is defined by $L_v=0$ and the other by $L_u=0$. For instance, $L_v=0$ just says that $X_v\to X_t$ is
surjective. The spaces on the unselected branch can both be nonzero.
\end{example}

\begin{example}[Independent choices on different branches]\label{ex:independent}
Extend the branches to $o\to u\to s\to s'$ and $o\to v\to t\to t'$,
again killing every path of length two. Now
\[
           U_1=\{o\},\qquad U_2=\{u,v\},\qquad U_3=\{s,t\}.
\]
There are $1\cdot2\cdot2=4$ maximal full subcategories $\C\subseteq\A$ for which $\bar H_\C$ is an equivalence. For instance, selecting
$u,t$ imposes $L_v=L_s=0$. Degree two uses the first branch and
degree three the second. No single longest path describes this choice.
\end{example}

\begin{example}[Lengths and multiplicities]\label{ex:multiplicity}
Add the arrow $o\to u$ to $o\to x\to u\to s$. There is a unique
longest path, but $p_1(u)=p_2(u)=1$. Thus
\[
 H^2X\cong L_x(X)\oplus L_u(X),\qquad H^3X\cong L_u(X).
\]
If the third cohomology is nonzero, so is the second.
In particular $k[-3]$ cannot be realized.

For $o\rightrightarrows u\to s$ we have
$H^2X\cong L_u(X)^{\oplus2}$, so $\dim_k H^2X$ is even.
In particular, $k[-2]$ cannot be realized. In $o\to u\rightrightarrows s$,
however, the parallel arrows end at a sink. Here $b_0=b_1=1$, so
Corollary~\ref{cor:count} gives an equivalence using all modules.
\end{example}

\subsection{A nonsemisimple algebra of natural operations}\label{subsec:nonsemi}

We now leave the radical-square-zero setting to illustrate the
fixed-target assertion of Theorem~\ref{thm:B}. Consider the quiver
and relations
\[
 o\ \mathop{\rightrightarrows}^{a,b}\ u
       \xrightarrow{c}v\xrightarrow{d}w,\qquad ca=0,\qquad dcb=0 .
\]
Let $R$ be the path algebra modulo these two relations, and set $E=S_o$.
In $P(o)$ the relations give
\[
 \Omega E=Ra\oplus Rb,\qquad Ra=ka\cong S_u,\qquad
 B=Rb=kb\oplus kcb .
\]
In these bases $B_c=1$. The covers $q_S,q_B$ send $e_u$ to $a,b$,
respectively, with kernels $Rc,Rdc$. Thus
$$
 0\to P(v)\xrightarrow{c}P(u)\xrightarrow{q_S} S_u\to0
$$
and
$$
 0\to P(w)\xrightarrow{dc}P(u)\xrightarrow{q_B} B\to0,
$$
where the first maps send $e_v$ to $c$ and $e_w$ to $dc$.
Splicing their direct sum with $P(o)\to E$ gives
$P_1=P(u)^2$ and $P_2=P(v)\oplus P(w)$. Here $m$ again denotes $\pd_R E$. The differentials satisfy $\im\partial_i\subseteq\rad P_{i-1}$ for $i=1,2$, so the resolution is minimal and $m=2$.
Since $\Hom_R(P_i,E)=0$ for $i>0$ and $\End_R(E)=k$, we have $\EE$.

\paragraph{Positive-degree operations.}
Write the arrow names for the corresponding structure maps of $X$.
The last differential gives
\[
 \Hom_R(\partial_2,X):X_u^2\longrightarrow X_v\oplus X_w,\qquad
 (x,y)\longmapsto(cx,dcy).
\]
Its cokernel is $H^2X=A_X\oplus W_X$, where
\[
 A_X=\Ext_R^1(S_u,X)\cong X_v/cX_u,\qquad
 W_X=\Ext_R^1(B,X)\cong X_w/dcX_u .
\]

Let $\pi:B\twoheadrightarrow S_u$ be the quotient map determined by $\pi(b)=a$.
The stable endomorphism algebras of $S_u$ and $B$ are both $k$, since
all their endomorphisms are scalar and neither is projective.
Commutation with $B_c=1$ gives $\Hom_R(S_u,B)=0$ and
$\Hom_R(B,S_u)=k\pi$. If $\pi$ factored through a projective, it
would lift through $q_S$ to $h:B\to P(u)$. But
$(dc)_{P(u)}h_u=h_w(dc)_B=0$, and $(dc)_{P(u)}$ is injective at $u$.
Thus $h_u=0$, forcing $h=0$ since $b$ generates $B$. Hence $[\pi]\ne0$.

To identify the induced operation, lift $\pi$ to the covers.
Since $\pi q_B=q_S$, the identity of $P(u)$ restricts to
$Rdc\hookrightarrow Rc$. This inclusion corresponds to
$P(w)\to P(v)$ sending $e_w$ to $d$, since the map labelled $c$
sends $d$ to $dc$. Precomposition therefore gives
\[
 \Delta_X=\Ext_R^1(\pi,X):A_X\longrightarrow W_X,\qquad
 [x]\longmapsto[dx].
\]

There are no nonzero maps in either direction between $S_o$ and either
$S_u$ or $B$. By \eqref{eq:HR}, with the summands ordered as
$H^1X,A_X,W_X$, we obtain
\[
                \Gamma\cong k\times
                  \begin{pmatrix} k&0\\ k&k\end{pmatrix}.
\]
The off-diagonal block is generated by $\Delta$, a natural transformation
which is the identity between the two copies of $k$ at $P(v)$.
The strictly lower triangular matrices give a nonzero square-zero
two-sided ideal, so the algebra is not semisimple.

\paragraph{An injective target.}
For a left module $N$ over the triangular block, the matrix units give
a linear map
\[
 \alpha:A=E_{11}N\longrightarrow B'=E_{22}N,\qquad x\longmapsto E_{21}x .
\]
A morphism to an arrow $\beta$ is a pair $(f_1,f_2)$ with
$\beta f_1=f_2\alpha$. In particular,
\[
 \Hom\big((A\xrightarrow{\alpha}B'),(k\xrightarrow{1}k)\big)
 \cong\Hom_k(B',k),\qquad (g\alpha,g)\longleftrightarrow g .
\]
Evaluation at the second vertex, $N\mapsto E_{22}N$, and $k$-duality are exact, so the target is injective.

For $Y=P(v)$ we have $Y_o=Y_u=0$, hence $\Hom_R(P_1,Y)=0$ and
$H^0Y=H^1Y=0$. The arrow $\Delta_Y$ is $k\xrightarrow{1}k$, so $F(Y)$
is injective. Commuting with the diagonal projections forces an
endomorphism of $H^2Y$ to be diagonal, and commuting with $\Delta_Y$
equates its entries. Thus Theorem~\ref{thm:B} gives
\[
 H^2:\End_{\Loc}(Y)\iso k\,1_{H^2Y}\subset\End_k(H^2Y).
\]

For $S_w$, we still have $H^1S_w=0$, but the triangular block is
$(0\to k)$. Its inclusion into $(k\xrightarrow{1}k)$ has no retraction,
since every map $(f_1,f_2)$ back satisfies $f_2=f_2\,1=0f_1=0$.
Thus $F(S_w)$ is noninjective.

\subsection{Why the lift must be constructed inside the subcategory}
\label{subsec:internal}

A proper full subcategory $\Dcat$ of a maximal one in Theorem~\ref{thm:C}
can realize every graded object while the induced functor
$\bar H_{\Dcat}$ fails to be full, even when all positive operations
are scalar.

\begin{example}\label{ex:internal}
Take the path algebra $R=kQ$ with no additional relations for the quiver
whose arrows are
\[
                o\xrightarrow{a}u,\qquad
                u\xrightarrow{b}v,\qquad u\xrightarrow{c}w .
\]
Set $E=S_o$. Every nonempty path starting at $o$ begins with $a$.
Thus the minimal projective resolution is
\[
                     0\to P(u)\to P(o)\to E\to0 .
\]
For any representation $M$, we have $H^0M=\ker M_a$ and
$H^1M=\coker M_a$. In this example $m=\pd_R E=1$, although the longest paths in $Q$ have length two. The module $E$ is exceptional, and $\Gamma=k$ by Lemma~\ref{lem:HR}. By Theorem~\ref{thm:B}, $\A$
satisfies \eqref{eq:C} and is the unique maximal subcategory of
Theorem~\ref{thm:C}.

Let $X$ have a copy of $k$ at each of $u,v$ with $X_b=1$.
Let $Y$ have a copy of $k$ at each of $u,w$ with $Y_c=1$.
All unspecified spaces and maps are zero. Then
\[
                H(E)=(k,0),\qquad H(X)=H(Y)=(0,k).
\]
Each of the three endomorphism algebras is $k$, and all morphisms
between distinct members of the triple vanish. Indeed, $E$ has support
disjoint from the other two. For $f:X\to Y$, commutativity along $c$
forces $f_u=0$, so $f=0$. The arrow $b$ gives the analogous assertion
for $Y\to X$.

Consider the full inclusions
\[
 \Dcat_X=\add(E\oplus X)
   \ \subsetneq\ \Dcat=\add(E\oplus X\oplus Y)
   \ \subsetneq\ \A .
\]
For sums of copies of $E,X,Y$, a morphism acts by a matrix on each
multiplicity space. Idempotents split into image and kernel separately
in these three spaces, so this also describes every direct summand.
In these coordinates,
\[
 H(A_0,A_X,A_Y)=(A_0,A_X\oplus A_Y).
\]
The image is invertible precisely when all three matrices are invertible.
Thus $W_{\Dcat}$ consists of isomorphisms and localization adds no maps.
In particular,
\[
 \Hom_{\Dcat[W_{\Dcat}^{-1}]}(X,Y)=0,\qquad
 \Hom_{\G}(H(X),H(Y))=k .
\]
The two blocks in $\Dcat_X$ give an equivalence via $H$ itself, as do
those in $\add(E\oplus Y)$. Thus $\Dcat$ realizes every graded object,
yet the missing maps from $X$ to $Y$ prevent \eqref{eq:C}.

In $\A$ the quotient maps $q_X:X\to S_u$ and $q_Y:Y\to S_u$ are
identities at $u$, so both belong to $W$. In $\A[W^{-1}]$, the composite $Q(q_Y)^{-1}Q(q_X)$ lifts the identity in degree one. But $S_u\notin\Dcat$, since every
$M\in\Dcat$ satisfies $\dim M_u=\dim M_v+\dim M_w$. This missing
intermediate object explains why Section~\ref{subsec:sufficiency} checks
that the comparison object $Z$ belongs to the chosen subcategory.
\end{example}

\section{Relation to earlier results and an open problem}\label{sec:literature}

\subsection{Representability and localization}\label{subsec:precedents}

\paragraph{Positive Ext with injective coefficients.}
Let $C_E=\bigoplus_{a=0}^{m-1}\Omega^aE$ as in
Section~\ref{subsec:operations}. Set $B=\End_R(C_E)$ and
$\underline B=\sEnd_R(C_E)$. Lemma~\ref{lem:HR} identifies $\Gamma$
with $\underline B^{\op}$. Thus left $\Gamma$-modules are right
$\underline B$-modules. Dimension shifting gives a natural isomorphism $\alpha_X$ from $F(X)$ to $\Ext_R^1(C_E,X)$. The right $\underline B$-action corresponds to pullback along endomorphisms of $C_E$ via
$$
 \alpha_X(v\cdot[b])=b^*\alpha_X(v)\qquad(v\in F(X),\ b\in B),
$$
where $[b]$ denotes the class of $b$ in $\underline B$.

Krause's duality formulas for injective coefficients
\cite[Theorem~2.9, Remark~2.12, Theorem~2.15 and Corollary~3.5]{K2}
explain the positive-degree part of Theorem~\ref{thm:B}. With the
right-module convention of \cite{K2}, we apply these results to
$R^{\op}$. Let $N$ be a finite-dimensional injective right
$\underline B$-module. Such a module is a direct summand of a finite
sum of copies of the dual of the left regular module, so it is also
injective among all right $\underline B$-modules.

To pass to the ordinary endomorphism algebra, take an injective envelope
$J_N$ of $N$ as a right $B$-module. Thus $N$ is essential in $J_N$,
meaning that every nonzero submodule of $J_N$ meets $N$ nontrivially.
The envelope is finite-dimensional, since $N$ embeds in a finite sum
of copies of $D({}_B B)$. As in \cite[Lemma~3.2]{K2}, the submodule
of $J_N$ annihilated by $\ker(B\to\underline B)$ contains $N$. The
inclusion splits over $\underline B$ by injectivity of $N$, and
essentiality makes the complement zero. Evaluation at $1$ therefore
identifies $\Hom_{\rmodcat B}(\underline B,J_N)$ with $N$. For every
finite-dimensional right $\underline B$-module $V$, a $B$-linear map
from $V$ to $J_N$ takes values in this annihilator. Hence
\[
          \Hom_{\rmodcat B}(V,J_N)
                \cong\Hom_{\rmodcat{\underline B}}(V,N).
\]
Apply this identification to \cite[Corollary~3.5, equations (3.2)
and (3.3)]{K2}. Taking the stable representing object $Z_N$ in the
category of all modules first, we obtain, for finite-dimensional $X$,
\[
 \begin{aligned}
 \Hom_{\rmodcat{\underline B}}(\Ext_R^1(C_E,X),N)
       &\cong\iHom_R(X,Z_N),\\
 \Hom_{\rmodcat{\underline B}}(\sHom_R(C_E,X),N)
       &\cong\Ext_R^1(X,Z_N).
 \end{aligned}
\]
At $X=C_E$ the left side of the second isomorphism identifies with
$N$ by evaluation at the stable class of the identity.
In Section~\ref{sec:positive}, Corollary~4.6 gives a finite-dimensional $Z\in\add T$ such that $F(Z)\cong N$ as left $\Gamma$-modules. Choose a $\Gamma$-linear isomorphism $\beta:F(Z)\iso N$. By Lemma~4.4, $Z$ represents the functor on the left of the first isomorphism restricted to $\A$ via the natural isomorphism
$$
 \iHom_R(X,Z)\xrightarrow{\sim}
 \Hom_{\rmodcat{\underline B}}(\Ext_R^1(C_E,X),N),
 \qquad [s]\longmapsto\beta F(s)\alpha_X^{-1}.
$$ Let $\B\subseteq\A$ be a full additive subcategory containing $E$ and every injective of $\A$, closed under finite direct sums and isomorphisms. Suppose $\EE$ holds, $Y\in\B$, and $F(Y)$ is an injective left $\Gamma$-module. If $F(Z_Y)\cong F(Y)$ as left $\Gamma$-modules for some $Z_Y\in\B\cap\add T$, Proposition~4.8 gives the natural isomorphism
$$
 (H^0,F):\Hom_{\Loc(\B)}(X,Y)\iso
 \Hom_k(H^0X,H^0Y)\oplus\Hom_\Gamma(F(X),F(Y))
$$
for every $X\in\B$.

\paragraph{Localization and rigidity.}
Krause \cite[Section~1.1 and Lemma~2.2.1]{K1} treats local objects and
additivity, respectively. Lemma~\ref{lem:local} uses the local-object
argument after passing to morphisms modulo injectives. Positive Ext
vanishes on injectives. Yet an embedding $E\hookrightarrow I$ into an injective module $I$ gives $H^0I\ne0$. Passing directly to the same stable category in all
degrees would lose this information. Formula~\eqref{eq:Z} keeps track
of it.

Buan and Marsh \cite[Lemma~2.5 and Theorem~4.4]{BM} work with a rigid
object $A$ of a triangulated category, so $\Hom(A,A[1])=0$.
In the derived category the direct choice
$A=\bigoplus_{i=0}^m E[-i]$ represents the sum of the Ext functors on
modules. However, the identity from the $E$ summand of $A$ to the
$E[-1][1]$ summand of $A[1]$ violates rigidity.

In a module category, rigidity of a subcategory means that $\Ext^1$
vanishes between any two of its objects. Consider representations of
$1\to2$. Let $f:X_1\to X_2$ be the arrow map of a representation $X$. Choose decompositions $X_1=\ker f\oplus U$ and $X_2=\im f\oplus V$. The restriction of $f$ to $U$ is an isomorphism onto $\im f$, and the quotient map induces an isomorphism $V\to X_2/\im f$. These give
$$
 X\cong(\ker f\to0)\oplus(\im f\xrightarrow{1}\im f)\oplus(0\to X_2/\im f).
$$
The three summands are direct sums of copies of $S_1$, $P(1)$ and $S_2$, respectively.
Here $S_1$ is injective, $S_2$ is projective, and $P(1)$ is both.
The nonsplit sequence
\[
                 0\to S_2\to P(1)\to S_1\to0
\]
rules out a rigid subcategory containing both the projectives and
the injectives, as required in \cite[Theorem~2.20]{JM}.

The two quotient constructions of Demonet and Liu
\cite[Theorems~3.2 and 3.5]{DL} require the rigid subcategory to
contain the projectives in the first case and the injectives in the
second. In this example rigidity excludes $S_1$ as a summand in the
first case and $S_2$ in the second. By the decomposition above, every object of the rigid subcategory is projective in the first case and injective in the second. The quotients of the rigid subcategory by maps factoring through projectives and through injectives, respectively, are therefore zero. The corresponding target categories of finitely presented modules are also zero. Let $o=1$ and $E=S_1$. The only nonsink is $1$, and $p(1)=1$ since the only path from $1$ to itself is the empty path. The path formulas for this quiver give $\EE$ for $E$ and $\Gamma\cong\Mat_1(k)\cong k$. Since $\Gamma$ is semisimple and $E$ is simple, Theorem~\ref{thm:B} gives an equivalence
$$
 (H^0,F):\Loc\xrightarrow{\ \sim\ }\Vect\times\Vect.
$$ These comparisons concern direct applications
with the indicated source categories and functors.

\subsection{Characters and realization}\label{subsec:remaining}

Let $U_+:\G\to\Vect$ send $(V_0,\ldots,V_m)$ to
$\bigoplus_{i>0}V_i$. For $\eta\in\Nat(U_+,U_+)$ and $1\le i\le m$, take the scalars $\lambda_i$ defined by $\eta_{k[-i]}(1)=\lambda_i$.
For $V\in\G$ and $v\in V_i$, let $f_v:k[-i]\to V$ send $1$ to $v$. By naturality,
$$
 \eta_V(v)=U_+(f_v)\eta_{k[-i]}(1)=\lambda_i v.
$$
Conversely, each $(\lambda_i)_{i=1}^m\in k^m$ defines a natural endomorphism by $\eta_V=\bigoplus_{i=1}^m\lambda_i 1_{V_i}$, since morphisms in $\G$ preserve degree. Composition corresponds to coordinatewise multiplication, so the map
$$
 \Nat(U_+,U_+)\longrightarrow k^m,\qquad
 \eta\longmapsto (\eta_{k[-i]}(1))_{i=1}^m
$$
is a $k$-algebra isomorphism.
By the principle of the representation--endomorphism
adjunction of Drummond-Cole, Hirsh and Lejay \cite[Theorem~1]{DHL},
a natural left $\Gamma$-action on $U_+$ amounts to an algebra map
$\Gamma\to k^m$. Requiring the $\epsilon_i$ to act as the given degree
projections makes this map a retraction of $\iota$ from
Section~\ref{subsec:necessity}. Suppose $\Dcat\subseteq\A$ is a full subcategory and $\bar H_{\Dcat}$ is an equivalence. By Lemma~\ref{lem:forced}, there exists a unique $\chivec=(\chi_i)_{i=1}^m\in\prod_{i=1}^m\Xi_i$ such that $\Dcat\subseteq\Cchi$. The discussion following the proof shows that $r(a)=(\chi_i(a))_{i=1}^m$ defines a retraction of $\iota$.

Let $r$ be any retraction of $\iota$ and $\chi_i$ its $i$th coordinate for $1\le i\le m$. The retraction determines the left $\Gamma$-modules $k_{\chi_i}$ but does not by itself provide $R$-modules $X_i\in\A$ such that $F(X_i)\cong k_{\chi_i}$ as left $\Gamma$-modules.
Definition~\ref{def:characters} requires witnesses with $H^0X_i=0$.
Suppose that $\EE$ holds, $\Gamma$ is semisimple, and $\chivec=(\chi_i)_{i=1}^m\in\prod_{i=1}^m\Xi_i$. For each $Y\in\Cchi$, semisimplicity makes $F(Y)$ an injective left $\Gamma$-module. Section~\ref{subsec:sufficiency} uses Proposition~\ref{prop:relative} to lift each graded map $H(X)\to H(Y)$ for $X,Y\in\Cchi$ to a morphism in $\Cchi[W_{\Cchi}^{-1}]$.

\begin{question}
Suppose $\pd_R E=2$, the module $E$ is not simple, and both $\EE$ and
$\SSS$ hold. Must there exist a finite-dimensional $R$-module $X$ with
\[
                  H^0X=H^2X=0,\qquad H^1X\ne0\,?
\]
\end{question}

Under the hypotheses of the question, Proposition~\ref{prop:realization} shows that such an $X$ exists if and only if $H(X_1)\cong k[-1]$ for some $X_1\in\A$. This condition is equivalent to $\bar H:\Loc\to\G$ being an equivalence before idempotent completion. The existence question remains open here.
Suppose that $\EE$ holds and $\Gamma$ is nonsemisimple. Let $X,Y\in\A$ be arbitrary, without assuming that $F(Y)$ is an injective left $\Gamma$-module. We also leave open whether, for every family of $k$-linear maps $u_i:H^iX\to H^iY$ for $1\le i\le m$ satisfying~\eqref{eq:naturality} and every $k$-linear map $u_0:H^0X\to H^0Y$, there exists $h\in\Hom_{\Loc}(X,Y)$ such that
$$
 H^i(h)=u_i\qquad(0\le i\le m).
$$ All
localizations and equivalences in the statements are those of ordinary
categories.

\end{document}